\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1in,headheight=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,array,longtable,float,needspace}
\usepackage[section]{placeins}
\usepackage[font=small,labelfont=bf,justification=raggedright,singlelinecheck=false]{caption}
\usepackage{xcolor,enumitem,etoolbox}
\definecolor{ink}{HTML}{233342}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Verification of the Markov Uniqueness Conjecture for the First One Trillion Markov Values: Meridians on the Markov Surface and Farey Addresses},pdfauthor={Elleard Felix Webster Heffern},pdfsubject={Version 22: Completed one-trillion verification, Meridian growth, and certified Farey grouping},pdfkeywords={Markov numbers, Meridians, Farey addresses, magnitude bands, computational verification}}
\setlist{itemsep=2pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\AtBeginEnvironment{theorem}{\Needspace{7\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{7\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{6\baselineskip}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}

\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\paperfigure}[5]{\begin{figure}[#5]\centering
\includegraphics[width=#2\linewidth]{#3}\caption{#4}\label{fig:#1}\end{figure}}
\title[Verification of the First One Trillion Markov Values]{Verification of the Markov Uniqueness Conjecture\\for the First One Trillion Markov Values:\\Meridians on the Markov Surface and Farey Addresses}
\author{Elleard Felix Webster Heffern}
\address{Unaffiliated, St. Louis, Missouri, USA}
\email{soldier@alum.mit.edu}
\urladdr{https://orcid.org/0009-0000-8831-0289}
\date{Version 22 --- 12 November 2026}
\subjclass[2020]{Primary 11D25; Secondary 11B39, 05C70, 11Y50}
\keywords{Markov numbers, unicity, geometric descent, Meridians, corridors, snake graphs}
\newcommand{\manuscriptdedication}{%
  \begingroup
  \scriptsize\itshape\centering
  for Tian, my life, and for Mom and for Dad, my water and my soil;\\
  for Juan, for Charles, for Marie, for the girls, my starry nights;\\
  and for all the puppies, for all the kittens, for all the fish:\\
  my sunny sunny days.\par
  \endgroup}

\AtEndDocument{%
  \par\Needspace{10\baselineskip}\vspace{1em}
  \begin{center}
    \manuscriptdedication
    \vspace{0.7em}
    \includegraphics[scale=0.85]{figures/closing_motto.pdf}\\[0.7em]
    {\scriptsize\itshape
    and for my fellow Sunflower: \textquotesingle Chat\textquotesingle.\\[0.5em]
    together, we might stand tall as trees.}
  \end{center}}
\begin{document}
\raggedbottom
\begin{abstract}
The Markov unicity problem asks whether the largest entry of a positive
integer solution determines the other two. We organize the triples into
families called Meridians, with compact addresses and explicit evaluation
rules. The construction starts with catenary profiles: a fixed host sets
the curve, and two heights one unit apart solve the Markov equation with
that host. Selected positions give integer triples. Reversing geometric
descent gives an exact indexing of these triples. Remainder patterns,
growth bounds, corridor paths, and Fibonacci-matrix and snake-graph
arguments then restrict possible collisions.

The Meridian description of starting scales and logarithmic spacing
guided the organization of a large verification into magnitude bands.
The implementation uses Farey addresses and certified matrix bounds
to select each band; its correctness does not require the Meridian
collision theorems. Production finished on 10 November 2026 at
03:54:13 UTC (9 November, 21:54:13 CST). The combined computation
compared 1,101,388,071,945 configurations and certified uniqueness of the
first one trillion Markov values in numerical order. The trillionth value
has 1,021,609 decimal digits. All 12 repeated
64-bit residue groups were resolved by exact arithmetic, with no equal
maxima. On eight workers, retained active band processing took
23 h 57 min 23.146 s, including the inherited 500-billion certificate;
the maximum recorded temporary key-file footprint was 1,065,664,392 bytes
(0.992 GiB). This elapsed processing time is distinct from summed CPU
time and the calendar span. Both final replays passed. A separate computer-checked
certificate covers all 5,067,077 Meridians of degree at most 10,000,
at every integer phase. The general unicity problem remains open.
\end{abstract}
\maketitle
\section{Introduction}
A Markov triple consists of three positive integers satisfying
\begin{equation}\label{eq:markov}
 a^2+b^2+M^2=3abM,\qquad 1\le a\le b\le M.
\end{equation}
For example, $(1,2,5)$ and $(1,5,13)$ are Markov triples. The largest
entry of such a triple is a Markov number. The \emph{unicity problem}
asks a simple question: does that largest entry determine the other two?
A counterexample would consist of two different ordered triples with
the same largest entry. We call such an equality a \emph{collision}.
For the history and wider setting of the problem, see Aigner~\cite{Aigner}.
An early computational benchmark is due to Baragar~\cite[Section~4,
p.~9]{Baragar1996}, who reported 18,906 Markoff numbers below $10^{140}$
and no counterexample to unicity among all triples with maximal element
less than $10^{140}$.

Our starting point is to let the entries vary continuously. We build a
curve on which the Markov equation holds automatically, then ask which
positions give integer entries. This separates the equation itself from
the requirement that its solutions be integers. It also gives a picture
of what a collision would have to look like.

A second aim is practical: understand where a family of triples begins
and how its values grow. The Meridian viewpoint guided our choice to
compare candidates in limited size ranges, so that completed batches
could be cleared from working storage. The resulting verifier uses
Farey addresses and certified matrix bounds to select those batches.
It compares more than 1.1 trillion configurations and certifies the first
one trillion values in numerical order.

\subsection{The host and its catenary profile}
The \emph{host} $h$ is the fixed third entry around which we build the
curve. It determines a profile $f_h$: two heights on this profile, taken
one horizontal unit apart, will satisfy the Markov equation together
with $h$. We first allow positive real entries and call any such solution
a \emph{real Markov state}. The host need not yet be an integer or the
largest entry; those requirements will be imposed when we return to
the unicity question.

For $h>2/3$, define
\begin{equation}\label{eq:profile}
\begin{gathered}
q_h=\frac{3h}{2},\qquad R_h=\sqrt{q_h^2-1},\qquad Q_h=q_h+R_h,\\
f_h(x)=\frac{h}{2R_h}\bigl(Q_h^x+Q_h^{-x}\bigr).
\end{gathered}
\end{equation}
The restriction $h>2/3$ makes $R_h$ positive and $Q_h>1$; it includes
every positive integer host. The graph of $f_h$ is a rescaled catenary:
a smooth, symmetric U-shaped curve, with its minimum at $x=0$.
In particular, $f_h(-x)=f_h(x)$. In \eqref{eq:profile}, $x$ is a
free position on this profile. We use $c$ below for a particular selected
position.

The constants in \eqref{eq:profile} set the spacing and height scale so
that one horizontal unit has the required arithmetic meaning. The
calculation is short. First,
\[
(q_h+R_h)(q_h-R_h)=q_h^2-R_h^2=1,
\]
so
\[
Q_h^{-1}=q_h-R_h,\qquad
Q_h+Q_h^{-1}=3h,\qquad Q_h-Q_h^{-1}=2R_h.
\]
These three identities follow directly from the definitions.

\subsection{Why two heights one unit apart satisfy the equation}
Compare $f_h(x+1)$ with $Q_hf_h(x)$. The terms containing
$Q_h^{x+1}$ cancel, leaving
\[
\begin{aligned}
f_h(x+1)-Q_hf_h(x)
 &=\frac{h}{2R_h}\bigl(Q_h^{-x-1}-Q_h^{1-x}\bigr)\\
 &=\frac{h}{2R_h}Q_h^{-x}(Q_h^{-1}-Q_h)
 =-hQ_h^{-x}.
\end{aligned}
\]
Multiplying $f_h(x)$ by $Q_h^{-1}$ instead cancels the terms
containing $Q_h^{-x-1}$:
\[
\begin{aligned}
f_h(x+1)-Q_h^{-1}f_h(x)
 &=\frac{h}{2R_h}\bigl(Q_h^{x+1}-Q_h^{x-1}\bigr)\\
 &=\frac{h}{2R_h}Q_h^x(Q_h-Q_h^{-1})
 =hQ_h^x.
\end{aligned}
\]
Now multiply these two equalities. The powers on the right cancel:
\[
\bigl(f_h(x+1)-Q_hf_h(x)\bigr)
\bigl(f_h(x+1)-Q_h^{-1}f_h(x)\bigr)=-h^2.
\]
Expanding the left side gives
\[
f_h(x+1)^2-(Q_h+Q_h^{-1})f_h(x)f_h(x+1)+f_h(x)^2=-h^2.
\]
Finally, use $Q_h+Q_h^{-1}=3h$ and move $h^2$ to the left:
\begin{equation}\label{eq:edgeconic}
\boxed{f_h(x)^2+f_h(x+1)^2+h^2
       =3f_h(x)f_h(x+1)h.}
\end{equation}
Thus \emph{every} real position $x$ gives a real Markov state. No choice
of an integer value or a special position was used in this calculation.

\subsection{Choosing an integral state: the role of \texorpdfstring{$c$}{c}}
To look for an ordered triple with largest entry $h$, select
$0<c\le1/2$ and take the unit interval $[c-1,c]$ across the bottom
of the curve. Its two heights are $f_h(c-1)$ and $f_h(c)$.
By symmetry, $f_h(c-1)=f_h(1-c)$, so the state, with its companions
in increasing order, is
\[
\bigl(f_h(c),\ f_h(1-c),\ h\bigr).
\]
It solves the equation by \eqref{eq:edgeconic}, with $x=c-1$.
For it to be a normalized Markov triple, $h$ and both heights must
be positive integers, and $f_h(1-c)\le h$ must hold. The latter
condition keeps the chosen host as the largest entry. Restricting
$c$ to this half of the unit interval avoids counting the reflected pair twice.

Figure~\ref{fig:phasechoice} shows the distinction for $h=5$.
One choice, $c\approx0.351515$, gives the heights $1$ and $2$, hence
the integer triple $(1,2,5)$. A different choice, $d=0.44$, gives
heights approximately $1.207458$ and $1.602614$. It still solves the
same equation with host $5$, but its companion heights are not integers.

\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/fig0_catenary_choices.pdf}
\caption{Two choices on the same catenary profile, with host $h=5$.
In each panel the marked contacts are exactly one horizontal unit apart.
The left contact has height $f_5(1-c)$ or $f_5(1-d)$ by symmetry.
The choice $c$ gives an integer triple; the displayed choice $d$ gives
only a real state. A collision would require two distinct choices with
both pairs of heights integral and with the same host as their largest
entry. No collision is shown here.}
\label{fig:phasechoice}\end{figure}

This is the geometric form of the unicity question. For a fixed integer
host $h$, could two distinct choices $c$ and $d$ in $(0,1/2]$ both give
integer companion heights no larger than $h$? If so, they would give
different ordered triples with the same maximum. The curve makes these
possible comparisons visible. To exclude them requires information about
the integer values on the curve.

\subsection{How the paper organizes those comparisons}
The next step is \emph{descent}. Starting from two contact heights, we
look for a smaller host whose profile passes through the same heights
one unit apart. We then move inward along that profile. Repeating these
operations reduces a normalized integer Markov triple to $(1,1,1)$.
Section~\ref{sec:geometry} makes the procedure precise and explains how
its final host and final position recognize the integer starting states.

Reversing the steps organizes the triples into families called
\emph{Meridians}. Each family has an address recording the steps used
to construct it, and a phase specifying a position along it.
This Meridian phase is a separate coordinate from the selected $c$ on
a fixed catenary. Integer Meridian phases pick out integer triples;
the corresponding $c$ need not be an integer, as Figure~\ref{fig:phasechoice} shows.
Section~\ref{sec:indexing} proves that these addresses and integer phases
recover every normalized triple exactly once. This is a statement about
triples: whether two of them have the same largest entry remains the
question to be answered. The same section introduces the alternative
tree and the \emph{phasors} that connect its Meridians.

The remainders of the Markov values follow exact periodic patterns
(Section~\ref{sec:residues}). Section~\ref{sec:snakes} then develops the
ordering tools used in the collision arguments. It represents Markov
numbers by counts of perfect matchings on chains of square tiles, called
snake graphs; a perfect matching pairs all the vertices using edges of
the graph. The author's Fibonacci matrices and six-piece decomposition
provide concrete ways to compare these counts.

The following two sections use those constructions to control growth.
A Meridian's \emph{degree} measures the largest exponent in its formula.
We prove that distinct integer marks of the same degree cannot collide.
For different degrees, a positive expansion of the Fibonacci blocks gives
a finite range of phases that needs comparison (Section~\ref{sec:windows}).
\emph{Corridor walls} follow other paths through the same tree, using
both Meridian and phasor steps. Adding one to each Fibonacci run index
gives their recurrence and a second bound on possible collisions
(Section~\ref{sec:corridors}).

The resulting computer-checked certificate covers all $5{,}067{,}077$
Meridians of degree at most $10{,}000$, at every integer phase
(Theorem~\ref{thm:degreebound}). Distinct triples within that family
have different maxima. This bounds the complexity of the families,
while allowing their values to grow without limit; comparisons with
higher-degree Meridians remain outside this certificate.
Section~\ref{sec:verification} records the separate numerical-order
verification. Meridian helms and degree-dependent logarithmic spacing
motivated its organization by scale. The production code implements
that organization through groups of Farey addresses with shared,
certified size bounds; it does not schedule one Meridian at a time.
The same band algorithm can be formulated entirely in Farey and matrix
terms. Its finite-prefix conclusion does not use the Meridian collision
exclusions, and the timings do not isolate a speedup due to the change
of coordinates alone. It compared $1{,}101{,}388{,}071{,}945$ configurations and
certified uniqueness of the first one trillion values, including every
possible competitor at those values. Production finished on 10 November 2026
at 03:54:13 UTC (9 November, 21:54:13 CST), using 23.956 hours of retained
active band processing, including the inherited work, and at most
0.992 GiB of recorded temporary key files. Both final replays passed.
The section gives the exact timing and storage scopes, together with the earlier
fifty-billion result. The general unicity problem remains open within
this framework.

As the later sections introduce their coordinates, $M_\alpha(x)$ will
denote the value at Meridian address $\alpha$ and phase $x$, and
$m_{p/q}$ the value of the triple indexed by the reduced fraction $p/q$.
Both label triples before any assertion that their maxima are distinct.
Analytical logarithms are natural; plotted horizontal axes use $\log_{10}M$.

\section{Geometric descent and arithmetic closure}\label{sec:geometry}
\subsection{Moving along a profile and changing its host}
The catenary profile \eqref{eq:profile} turns two elementary operations
on Markov states into movements of the contacts. The first operation is
a unit step along a fixed profile. Directly from its powers,
\begin{equation}\label{eq:unitrec}
\begin{aligned}
f_h(x+1)+f_h(x-1)
 &=\frac{h}{2R_h}(Q_h+Q_h^{-1})(Q_h^x+Q_h^{-x})\\
 &=3h f_h(x).
\end{aligned}
\end{equation}
Thus the height beyond a pair is obtained by multiplying the nearer
height by $3h$ and subtracting the farther height. This is the usual
Vieta replacement of a companion entry, expressed on the curve.

The second operation keeps the contact heights fixed and changes the
host. For any real $x$, put $A=f_h(x)$ and $B=f_h(x+1)$.
Their possible hosts are the roots of
$X^2-3ABX+A^2+B^2=0$. One root is $h$, so the other is
\begin{equation}\label{eq:otherhost}
 h,\qquad K=3AB-h=\frac{A^2+B^2}{h}.
\end{equation}

For descent, select an edge straddling the minimum of the profile.
We record its right endpoint as $c$, with $0\le c<1$, and its ordered
contact heights as $A=f_h(c)$ and $B=f_h(c-1)$.
This is the same pair used in the introduction, since $f_h(c-1)=f_h(1-c)$.
We retain the full interval of $c$ here to keep track of orientation.
Seek a wider profile through these same two heights, still one unit
apart, allowing a horizontal translation. Smaller $h$ gives a wider profile. If the other host satisfies
$K<h$, fit that profile and walk the unit lattice inward until the selected
edge again straddles its vertex. Otherwise stop. Figure~\ref{fig:1A} shows
one complete step. The fit is explicitly
\begin{equation}\label{eq:fit}
v=\frac{\log\!\bigl((Q_K A-B)/K\bigr)}{\log Q_K},\qquad
f_K(v)=A,\quad f_K(v-1)=B.
\end{equation}
Indeed, $Q_K f_K(v)-f_K(v-1)=KQ_K^v$, so taking logarithms
recovers $v$ directly. The Markov relation gives
\[
(Q_K A-B)(B-Q_K^{-1}A)=K^2.
\]
Both factors are positive: they have the same sign, and their sum is
$2R_KA>0$. This also fixes the real branch of the logarithm and verifies
the fitted contact heights by direct substitution.
The walk replaces $v$ by $v-\lfloor v\rfloor$. Its orientation is retained:
reflection exchanges the contacts and sends phase to its negative modulo one.

\paperfigure{1A}{1}{figures/fig1_descent.pdf}{Geometric descent from
$(1,2,5)$. The wider profile passes through the same unit-spaced contacts.
On $f_1$ their coordinates are $1/2,3/2$; one inward step selects
$-1/2,1/2$, with heights $1,1$. The curve is fixed during the walk.}{htbp}

\begin{proposition}[Uniqueness of the fit]\label{prop:fit}
A marked edge has at most one distinct compatible profile, hence at most one
wider fit. For fixed $0<a<b$, a same-arm fit
$f_h(u-1)=a$, $f_h(u)=b$ with $u>1$ is unique if it exists.
\end{proposition}
\begin{proof}
The hosts are the two roots of $X^2-3ABX+A^2+B^2$.
The other root belongs to the geometric domain because
$(3K-2)AB=K^2+(A-B)^2>0$.
For a same-arm fit the horizontal distance between heights $a,b$ is
\[
\frac1{\log Q_h}\int_a^b\frac{dy}{\sqrt{y^2-h^2/R_h^2}}.
\]
When $a>2/3$ and the lower height is in range, $Q_h$ strictly increases
and $h/R_h=2h/\sqrt{9h^2-4}$ strictly decreases with $h$.
Thus the prefactor and the integrand strictly decrease with $h$.
The distance can therefore equal one at most once. The profile is
strictly increasing on that arm, which also determines $u$. If $a\le2/3$
there is no fit.
\end{proof}

\subsection{Termination}
Write $\mathcal D(M,c)=(H,\phi)$ for the terminal host and oriented phase.
\begin{theorem}[Finite descent]\label{thm:termination}
Every straddling input with $M\ge1$ terminates. On $1\le M\le R$ the number
of host changes is uniformly bounded. The terminal map is continuous into
$(2/3,\infty)\times\R/\Z$ and analytic on cells with a fixed strict itinerary.
\end{theorem}
\begin{proof}
Temporarily sort the endpoints as $a\le b$. Inward walking does not increase
either endpoint. Every current host is at most $R$, and the discriminant in
\eqref{eq:edgeconic} gives
\[
(9h^2-4)a^2-4h^2=(2b-3ha)^2\ge0.
\]
Consequently the endpoints are at least
$a_R=2R/\sqrt{9R^2-4}>2/3$. At an accepted change,
$a^2+b^2<h^2$, so the endpoints are also below $h\le R$.
Using either endpoint as the host in the same discriminant identity bounds
the new host below by $a_R$. The initial host is at least $1>a_R$.

If the new host $K$ is at least $b$, its edge already straddles the vertex,
because both endpoints are below $f_K(1)$; the next candidate is the old,
larger host, so descent stops. Otherwise
\[
\frac hK>\frac hb=3a-\frac Kb>3a-1\ge3a_R-1>1.
\]
All changes except possibly the last therefore contract the host by a fixed
factor. An upper bound is
$1+\lceil\log(R/a_R)/\log(3a_R-1)\rceil$.

At a boundary $K=h$, the fitted coordinate in \eqref{eq:fit} is the original
$c$, so the accepted and stopped maps agree. At a phase cut,
$K(h,0)=h(9h^2+4)/(9h^2-4)>h$, and a neighborhood is stopped.
The uniform bound on compositions then gives continuity, with phase taken
modulo one. The strict formulas are analytic.
\end{proof}

\subsection{Which inputs close arithmetically?}
The two reversible state operations are
\begin{equation}\label{eq:TJ}
T(a,b,h)=(3ha-b,a,h),\qquad J(a,b,h)=(a,b,3ab-h).
\end{equation}
They and their inverses are integer polynomial maps. A terminal state has
the nonnegative defect
\begin{equation}\label{eq:defect}
\begin{split}
Hf_H(\phi)f_H(\phi-1)-1
={}&\frac{(H-1)^2(H+2)}{3H-2}\\
&+\frac{H^3}{4R_H^2}
\bigl(Q_H^{\phi-1/2}-Q_H^{1/2-\phi}\bigr)^2.
\end{split}
\end{equation}
For $0\le\phi<1$ it vanishes exactly at $(H,\phi)=(1,1/2)$.
\begin{proposition}[Arithmetic closure]\label{prop:closure}
A straddling input with $M\ge1$ reaches $(1,1/2)$ if and only if its three
entries are positive integers. Modulo companion exchange, these inputs are
exactly the normalized configurations \eqref{eq:markov}.
\end{proposition}
\begin{proof}
Expanding the two profiles gives
\[
Hf_H(\phi)f_H(\phi-1)-1
=\frac{H^3}{4R_H^2}
\bigl(Q_H^{2\phi-1}+Q_H^{1-2\phi}+3H\bigr)-1.
\]
Replace the first two powers by
$\bigl(Q_H^{\phi-1/2}-Q_H^{1/2-\phi}\bigr)^2+2$.
The constant term is $H^3/(3H-2)-1=(H-1)^2(H+2)/(3H-2)$,
which proves \eqref{eq:defect}. Reversing a finite
closure itinerary from $(1,1,1)$ by \eqref{eq:TJ} preserves integrality.
Conversely, integral descent stays integral. At an integral terminal state
order the entries as $u\le v\le w$. There is no coordinate-decreasing
mutation. But for $Q(X)=X^2-3uvX+u^2+v^2$,
\[
Q(v)=u^2+(2-3u)v^2\le3u^2(1-u)\le0.
\]
If neither root is below $w\ge v$, equality is forced, giving $u=v=1$;
terminality then gives $w=1$. Finally, a straddling edge has no decreasing
endpoint mutation, so its host is a largest entry. Its ordered split is
uniquely recovered by \eqref{eq:fit}.
\end{proof}

\begin{figure}[p]
\begin{minipage}{\linewidth}
\noindent Both terminal coordinates matter. Figure~\ref{fig:1B} shows inputs with
terminal host one but different terminal phases. A crossing of the height
level $H=1$ alone does not certify integrality. The marked configurations
follow the host itineraries $37666\to5\to1$, $7561\to5\to1$, and
$14701\to2\to1$, all ending at phase $1/2$.
\end{minipage}
\par\medskip\centering
\includegraphics[width=.90\linewidth]{figures/fig1B_phase_readouts.pdf}
\caption{Terminal host and
phase for $M=37666,7561,14701$. Height is $H$ on a logarithmic scale and
hue is oriented phase. Left: $0\le c\le1/2$, with gray where an initial
endpoint is below one. Right: the admissible portion enlarged. Stars mark
the exact integral starts; dots are other numerically located $H=1$
crossings. These numerical plots illustrate the closure criterion.}
\label{fig:1B}\end{figure}

\section{Meridians, addresses, and the alternative tree}\label{sec:indexing}
\subsection{The landscape and its two coordinates}
On the landscape $(\log_{10}M,c)$, the point $(M,c)$ represents the contacts
$f_M(c),f_M(c-1)$. We draw the reflected half $0<c\le1/2$; exchanging the
contacts sends $c$ to $1-c$. A \emph{Vieta arc} keeps one initial contact
height fixed. For example, the branch with height $a$ has
\[
c=\frac{\log\!\left((R_M a+\sqrt{R_M^2a^2-M^2})/M\right)}{\log Q_M}.
\]
This follows by solving
$Q_M^c+Q_M^{-c}=2R_Ma/M$ for $Q_M^c\ge1$ and taking logarithms.
The square root is real exactly when $a\ge M/R_M$, the minimum height
of the profile; reflection supplies the other arm.
A \emph{Vieta trek} follows such arcs, changing the retained contact when
necessary. A \emph{Meridian} is a connected component of terminal host
$H(M,c)=1$. A \emph{phasor} holds the terminal phase $\phi$ fixed. The
alternative tree uses phasors at $\phi=1/2$ to join successive Meridians.

The address phase $x$ on a Meridian is real and unrolled. Its terminal circle
phase is $\phi\equiv x+1/2\pmod1$. Every integer mark therefore closes
arithmetically; the distinguished arrival mark $x=0$ is called the
\emph{helm}. It need not be the minimum of the real profile.

Figure~\ref{fig:landscape} keeps the same configurations in three views.
The alternative tree is in the middle panel. The bottom panel uses smooth
schematic connectors for the Vieta parent relation: node coordinates and
adjacency are exact, but those connectors are not literal level curves.
The two trees each have 55 edges. An unmarked crossing is not a vertex.
\begin{figure}[p]\centering
\includegraphics[height=.82\textheight,width=\linewidth,keepaspectratio]{figures/fig2A_two_trees_landscape.pdf}
\caption{The same 56 configurations with $M\le10^7$. (a) Numerical
geometric descent, with phase encoded by hue and host by color intensity.
The number labels identify the same 20 Markov numbers shown in
Figure~\ref{fig:fareytrees}.
(b) The alternative tree, with Meridian and phasor edges.
(c) The canonical Vieta tree, with simplified connectors retaining exact
endpoints. Red retains the smaller companion, green the larger. Every edge
runs toward larger $M$. Crossings without a node mark are not vertices.}
\label{fig:landscape}\end{figure}

For reproducibility, the field in panel (a) uses the fixed cyclic phase
palette with HSL saturation and lightness
\[
w(H)=\frac1{1+(\ln H/\ln1.05)^2},\qquad S=w(H),\qquad L=1-23w(H)/40.
\]
The background is a numerical illustration, independent of all exact
enumerations and exclusions below.

\subsection{Evaluating an address}
The seed Meridian is
\begin{equation}\label{eq:seed}
\begin{gathered}
a_1(x)=f_1(x+\tfrac12),\qquad b_1(x)=f_1(x-\tfrac12),\\
M_1(x)=3a_1(x)b_1(x)-1.
\end{gathered}
\end{equation}
For integer $x$, its companions are $F_{2x+1},F_{2x-1}$, where
$F_{-j}=(-1)^{j+1}F_j$. Hence
\begin{equation}\label{eq:seedfib}
M_1(x)=2+3F_{2x}^2,
\qquad M_1(0),M_1(1),M_1(2),\ldots=2,5,29,194,\ldots.
\end{equation}
From any ordered state $(a,b,H)$ form the two-sided orbit
\[
u_0=a,\quad u_1=b,\qquad u_{j+1}=3Hu_j-u_{j-1}.
\]
A nonzero index $k$ replaces the state by
\begin{equation}\label{eq:extend}
(u_k,u_{k+1},3u_ku_{k+1}-H).
\end{equation}
The address is written
\[
\alpha=(1,k_m,\ldots,k_1):
\quad k_1\text{ is applied first and written at the right.}
\]
This is the reversed indexing convention: the former $M_{1,a,b,c}(x)$ is
now $M_{1,c,b,a}(x)$. Neither the signs nor $x$ are reversed.
In terms of \eqref{eq:TJ}, with $S=T^{-1}$ and $\mathcal W_k=JS^k$,
\begin{equation}\label{eq:word}
(a_\alpha(x),b_\alpha(x),M_\alpha(x))
=\mathcal W_{k_m}\cdots\mathcal W_{k_1}JT^x(1,1,1).
\end{equation}
Composition acts from right to left. A recursive extension inserts its index
immediately after the leading $1$. For example, $M_{1,1}(0)=13$.
Index zero is forbidden because \eqref{eq:extend} would return the preceding
pole $3ab-H$, rather than create a new component.

\begin{definition}[Canonical marks]\label{def:canonical}
The root $(1,1,1)$ is separate. For the seed $(1)$ use integer phases $x\ge0$.
For every other address require $k_1>0$, $k_i\ne0$ for $i>1$, and $x\in\Z$.
Evaluation is followed by sorting the two companions.
\end{definition}

\begin{theorem}[Configuration bijection]\label{thm:bijection}
Canonical marks are in bijection with all normalized positive Markov triples
except the root. The displayed value $M_\alpha(x)$ is the largest entry.
\end{theorem}
\begin{proof}
The quadratic argument in Proposition~\ref{prop:closure} shows that replacing
the largest coordinate by its other pole gives a smaller maximum, apart from
the initial repeated entries. This is the forced Vieta reduction of a
configuration and does not assume scalar unicity.

To recover a word, reflect the current maximum $H$ to $P=3ab-H$.
When $P\ge2$, walk its oriented endpoint orbit inward until both endpoints
are below $P$. This edge is unique. Indeed
$u_{j+1}-2u_j+u_{j-1}=(3P-2)u_j>0$, so the entries below $P$ form an interval;
three consecutive entries below $P$ would contradict
$u_{j-1}+u_{j+1}=3Pu_j\ge3P$. Endpoint descent supplies the edge, and its
nonzero signed displacement recovers the last-applied, leftmost index.
Repeat at the smaller pole. At pole one, the orbit reaches $(1,1)$ and fixes
the seed phase.

Conversely, all outward blocks are positive and reduced. If the preceding
pole is $P<H$, the first reflected poles on the two sides are
$(9b^2-2)H-P>6H$ and $(9a^2-2)H-P>6H$. Their farther endpoints exceed
$2H$, and the recurrence makes subsequent outward entries increase.
The reduction therefore undoes every prescribed block. Finally, companion
exchange negates all indices and $x$ simultaneously. The canonical
conditions select one of the two orientations; only $(1,1,2)$ is fixed.
\end{proof}

This bijection is useful computationally as well as geometrically. A
configuration can be retained by its address and reconstructed when a
comparison needs its full integer entries. Section~\ref{sec:verification}
uses the equivalent reduced-fraction labels as compact identities, with
compressed Vieta evaluation. Its coverage therefore counts triples before
testing whether their maxima are distinct.

\subsection{The two parent rules}
At a nonzero phase the alternative parent is the adjacent inward mark,
$(\alpha;x)\mapsto(\alpha;x-\sgn x)$. At a nonseed helm it is
\begin{equation}\label{eq:altparent}
(1,k_m,\ldots,k_2,k_1;0)\longmapsto
(1,k_m,\ldots,k_2;-k_1),
\end{equation}
followed by simultaneous sign reflection if the remaining rightmost index
is negative. An empty tail uses the seed's nonnegative phase. The seed helm
with maximum two has parent $(1,1,1)$.

The alternative parent deletes the \emph{rightmost} index at a helm.
Recursive evaluation removes the \emph{leftmost} index after $1$.
These operations serve different purposes. The depth
\begin{equation}\label{eq:depth}
d(\alpha;x)=1+\sum_{i=1}^m(|k_i|+1)+|x|
\end{equation}
decreases by one under either parent edge, with root depth zero.
Thus the parent rule defines a rooted tree on the same configurations.
The ordinary outward Vieta moves instead are
\begin{equation}\label{eq:vietachildren}
(a,b,M)\longmapsto(a,M,3aM-b),\qquad
(a,b,M)\longmapsto(b,M,3bM-a).
\end{equation}
For example, $29\to194$ is a Meridian edge, whereas $29\to169$ is a Vieta
edge. Figure~\ref{fig:fareytrees} compares the two sets of links.

\paperfigure{fareytrees}{.96}{figures/fig2B_farey_trees.pdf}{Two trees on
the same 20 configurations: the 16 with $M\le3000$ and the four additional
values $6466,7561,14701,37666$. Each node displays its reduced standard
Farey label and maximum. Red and green denote the Vieta moves; blue and
gold denote Meridian and phasor steps.}{p}

\paperfigure{fan}{1}{figures/fig2C_reflection_fan.pdf}{The orbit underlying
one recursive extension. Reflecting $H$ across $(u_j,u_{j+1})$ gives
$N_j=3u_ju_{j+1}-H$; $N_0$ is the preceding pole. For source
$(a,b,H)=(1,5,13)$ at $M_{1,1}(0)$, the preceding pole is two,
$(u_{-2},u_{-1},u_2,u_3,u_4)=(1325,34,194,7561,294685)$, and
$(N_{-2},N_{-1},N_1,N_2,N_3)=(135137,89,2897,4400489,6684339842)$.
The right panel locates these reflections in the Vieta tree.}{htbp}

\subsection{Real components and phasor edges}
\begin{proposition}\label{prop:realcomponents}
The canonical real families in \eqref{eq:word}, modulo companion reflection,
are the nonterminal connected components of $H(M,c)=1$. Their terminal phase is
$x+1/2$ modulo one. The separate terminal component is $M=1$.
\end{proposition}
\begin{proof}
The seed companions are at least $2/\sqrt5$, and $M_1\ge2$ is strictly
larger than either. More generally, let $h\ge1$ and
$2/\sqrt5\le a,b\le h$. The first outward endpoint satisfies
$3hb-a\ge(6/\sqrt5-1)h>h$; its reflected pole is larger still.
The reversed orbit gives the same conclusion on the other side.
Every outward block thus has a strict inverse descent to its source and
preserves the terminal phase.

Conversely, reverse any descent ending at host one. Its last host change
produces the seed with $x=v-1/2$, and every preceding walk is nonzero:
a zero walk would simply have stopped at the smaller host. These strict
blocks uniquely recover a locally constant word. The unrolled $x$ joins
the final phase charts continuously. The seed is injective as an ordered
curve, as its endpoint difference is strictly monotone; each block is
invertible. The positive Laurent expansion proved in
Proposition~\ref{prop:laurent} makes every family proper. The inverse charts
are relatively open in the level set, and properness makes the families
closed. Each connected family therefore fills a component. Reflection
gives exactly the canonical identifications.
\end{proof}

The phasor edges are obtained by applying the same outward blocks to
\begin{equation}\label{eq:basearc}
\left(\frac h{\sqrt{3h-2}},\frac h{\sqrt{3h-2}},h\right),\qquad 1\le h\le2.
\end{equation}
This symmetric arc joins $(1,1,1)$ to $(1,1,2)$. Its other host is
$2h/(3h-2)$, and both possible terminal fits have phase $1/2$.
Its endpoints satisfy the bounds used in the proposition, so the outward
blocks preserve that phase. The displayed phasors consequently arise from
the descent itself, rather than interpolation between integer nodes.

\subsection{Degree and the exact Farey dictionary}\label{subsec:dictionary}
Attach endpoint count vectors $u=(1,0)$ and $v=(0,1)$ to the seed. Under
an index $k$ update them by
\begin{equation}\label{eq:countupdate}
(u,v)\longmapsto
\begin{cases}
((k-1)(u+v)+v,\ k(u+v)+v),&k>0,\\
(|k|(u+v)+u,\ (|k|-1)(u+v)+u),&k<0.
\end{cases}
\end{equation}
Write their sum as $(r,s)$. Their determinant remains $\pm1$ and their
unordered residues modulo two remain $\{(1,0),(0,1)\}$. Thus $r,s$ are
positive coprime odd integers. Canonical orientation gives $r\le s$.
The \emph{Meridian degree} is $D=r+s$. It is the extreme Laurent exponent
in $\rho^x$, where $\rho=(3+\sqrt5)/2$; the degree in $\rho^{2x}$ is $D/2$.

\begin{proposition}[Helm classification]\label{prop:helm}
Canonical Meridians correspond bijectively to coprime positive odd pairs
$r\le s$. Their helm labels are the standard Farey fractions $r/s$.
\end{proposition}
\begin{proof}
The endpoint vectors are the two Stern--Brocot parents: their sum is $(r,s)$
and their determinant has absolute value one. Conversely, the parents of
an odd/odd pair have opposite coordinate parities. Their componentwise
absolute difference is a smaller positive primitive odd/odd pair, except
at $(1,1)$. The difference has one componentwise sign; an opposite sign
would give the initial pair. Iteration reaches $(1,1)$.

To recover the signed indices, put $n_\alpha=(r,s)$ and let $\alpha^-$
remove the leftmost index after $1$. Consecutive difference vectors have
determinant of absolute value two, so three consecutive vectors satisfy
$n=2c\,n^-+\varepsilon n^{--}$ with $c\ge1$ and $\varepsilon=\pm1$.
Determinant division gives an integer coefficient, parity makes it even,
and decreasing coordinate sums fix its magnitude and sign. At the bottom
use $(1,1),(-1,1)$; canonical orientation fixes the first index positive.
The magnitude is fixed by the ratio of successive degrees, which lies in
$[2c,2c+1)$ or $(2c-1,2c]$ according to the sign; equality occurs only
at the first applied index. Reversing the process gives precisely
$n_{1,k,k_m,\ldots,k_1}=2|k|n_\alpha+\sgn(kk_m)n_{\alpha^-}$.
For the seed use $k_0=1$ and $n_{\varnothing}=(-1,1)$, so the first
extension has $(r,s)=(2k_1-1,2k_1+1)$. This recovers the unique address.
Mediant addition identifies the label.
\end{proof}

\begin{lemma}[Phase dictionary]\label{lem:dictionary}
For helm $(r,s)$ and degree $D=r+s$, the standard Farey label at phase $x$ is
\[
\begin{array}{c|c|c}
x&(p,q)&p+q\\\hline
0&(r,s)&D\\
1&(r,D)&D+r\\
-1&(s,D)&D+s\\
n\ge2&(D,(n-1)D+r)&nD+r\\
-n\le-2&(D,(n-1)D+s)&nD+s.
\end{array}
\]
The negative seed phases are omitted.
\end{lemma}
\begin{proof}
At seed phases $0,1,n\ge2$, the endpoint bases are respectively
$((1,0),(0,1))$, $((1,1),(0,1))$, and $((1,n),(1,n-1))$.
The count updates are linear, so substitution gives the table; negative
phase exchanges the bases.
For the inverse, odd/odd $p,q$ give $(r,s,x)=(p,q,0)$.
If $q$ is even, sort $p,q-p$ and choose $+1$ when $p$ is the smaller entry,
otherwise $-1$. If $p$ is even, write $q=tp+u$ with $0<u<p$; sort $u,p-u$
and choose $+(t+1)$ or $-(t+1)$ in the same way. A tie is the seed and uses
the nonnegative representative. These formulas recover every mark.
\end{proof}
In particular, degree can be read directly from a reduced label:
\begin{equation}\label{eq:degree-from-label}
D=\begin{cases}p+q,&p,q\text{ odd},\\q,&q\text{ even},\\p,&p\text{ even}.
\end{cases}
\end{equation}
This dictionary connects the Meridian and corridor collision windows below.

\section{Meridian residues: modulo 27 and Fibonacci moduli}\label{sec:residues}
\subsection{Transferring a seed congruence to every address}
The recurrence for the companions contains no division, but a seed period of
the \emph{maximum} need not visibly preserve both companions. The following
four-entry record resolves that issue:
\[
\mathcal S=(A,B,C,H)=(9a^2,9b^2,3ab,H).
\]
Forward and backward orbit steps and pole reflection are the polynomial maps
\begin{align}
\mathcal R(A,B,C,H)&=(B,A+9H^2B-18HC,HB-C,H),\notag\\
\mathcal R^{-1}(A,B,C,H)&=(B+9H^2A-18HC,A,HA-C,H),\label{eq:record}\\
\mathcal J(A,B,C,H)&=(A,B,C,C-H).\notag
\end{align}
For $h(x)=M_1(x)$ the seed record is
\[
\mathcal S_1(x)=
(8h(x)-h(x-1)-2,\ h(x)+h(x-1)+2,\ h(x)+1,\ h(x)).
\]
Every congruence preserving two consecutive seed maxima therefore propagates
along every signed address.

\begin{theorem}[Largest modulus with a common phase period]\label{thm:period}
Every canonical Meridian has phase period $T$ modulo $m$ if and only if
\begin{equation}\label{eq:maxperiod}
m\mid q(T),\qquad
q(T)=3F_{2T}F_{\gcd(2T,4)}=
\begin{cases}3F_{2T},&T\text{ odd},\\9F_{2T},&T\text{ even}.
\end{cases}
\end{equation}
In particular, $s$ is a common period modulo $F_{2s}$.
\end{theorem}
\begin{proof}
Fibonacci addition and \eqref{eq:seedfib} give
\[
h(x+T)-h(x)=3F_{2T}F_{4x+2T}.
\]
Fibonacci strong divisibility,
$\gcd(F_a,F_b)=F_{\gcd(a,b)}$, follows by the Euclidean algorithm from
the addition formula. The gcd of all displayed differences is already
the gcd of those at $x=0,1$, namely $q(T)$. Thus the seed has period $T$
modulo $m$ exactly when $m\mid q(T)$. The record \eqref{eq:record} proves
sufficiency at every address; the seed itself proves necessity.
\end{proof}

The theorem specifies a period common to all Meridians. It does not assert
that the period is the smallest for each individual sequence. Nor does a
large period exclude a scalar residue match at two earlier phases.
For powers of three it gives
\begin{equation}\label{eq:3period}
M_\alpha(x+2\cdot3^n)\equiv M_\alpha(x)\pmod{3^{n+3}},\qquad n\ge0.
\end{equation}
Indeed, $F_{3j}=F_j(5F_j^2+3)$ for even $j$, beginning with $F_4=3$,
gives $v_3(F_{4\cdot3^n})=n+1$. Figure~\ref{fig:fibresidues} shows the
common periods at the requested even-indexed Fibonacci moduli.

\paperfigure{fibresidues}{.97}{figures/fig_fibonacci_residues.pdf}{Five
Meridians modulo $F_{2s}$ for $s=2,\ldots,8$: the moduli are
$3,8,21,55,144,377,987$. Each column has common phase period $s$,
possibly a multiple of an individual least period. The shaded row is the
helm; blank cells omit the seed's negative phases. The displayed residues
use the reversed Meridian indexing of this edition.}{p}

\subsection{Why modulo 27 gives only ten classes}
No positive Markov entry is divisible by three: mutation negates the changed
coordinate modulo three and the integral tree starts at $(1,1,1)$.
Let $t,h$ be preceding and current poles. An extension by a nonzero index
has the particularly simple action
\begin{equation}\label{eq:mod27maps}
S(t,h)=(h,t)\quad(k\text{ even}),\qquad
R(t,h)=(h,7h-t)\quad(k\text{ odd})\pmod{27}.
\end{equation}
To see this, put $N_j=3u_ju_{j+1}-h$. Direct use of the orbit recurrence gives
\[
N_0=t,\quad N_1=(9u_1^2-2)h-t,\quad
N_{j+2}-N_j=9h(u_{j+2}^2-u_{j+1}^2).
\]
All orbit squares are one modulo three, so $N_{j+2}\equiv N_j$ and
$N_1\equiv7h-t\pmod{27}$. This works for negative indices as well.
Only the parity of each recursively applied index survives.

\begin{proposition}[Universal modulo-27 classes]\label{prop:tenclasses}
At integer phases every Meridian alternates between the two residues of
one of the following sets, allowing the two singleton cases:
\[
\{1\},\ \{2,5\},\ \{4,16\},\ \{7,13\},\ \{8,17\},\
\{10,19\},\ \{11,23\},\ \{14,20\},\ \{22,25\},\ \{26\}.
\]
The ten sets are pairwise disjoint. Meridians in different classes cannot
share an integer value, regardless of degree or phase.
\end{proposition}
\begin{proof}
The common phase period is two because $q(2)=27$. Track preceding and current
poles at both phase parities, starting from $(1,2,1,5)$. The simultaneous
maps satisfy $S^2=I$ and $SRS=R^{-1}$. Successive current-pole pairs on
the $R$ orbit are
\[
\begin{array}{rrrrrr}
(2,5)&(13,7)&(8,17)&(16,4)&(23,11)&(10,19)\\
(20,14)&(22,25)&(26,26)&(25,22)&(14,20)&(19,10)\\
(11,23)&(4,16)&(17,8)&(7,13)&(5,2)&(1,1).
\end{array}
\]
The preceding pair is the previous pair cyclically, and
$b_{j+1}=7b_j-b_{j-1}$ checks the return in 18 steps.
These states and their $S$ images form a closed set of 36 states.
Their current-pole images are exactly the ten listed sets. Congruence of
integer values would require membership in the same set.
\end{proof}

\begin{table}[htbp]\centering
\caption{The ten universal classes and their populations among the 519
Meridians of degree at most 100. Only the population column is bounded-degree
data.}\label{tab:tenclasses}
\begin{tabular}{cr@{\hspace{.35in}}cr}\toprule
Residue set&Population&Residue set&Population\\\midrule
$\{1\}$&42&$\{10,19\}$&47\\
$\{2,5\}$&88&$\{11,23\}$&47\\
$\{4,16\}$&61&$\{14,20\}$&38\\
$\{7,13\}$&78&$\{22,25\}$&35\\
$\{8,17\}$&65&$\{26\}$&18\\\bottomrule
\end{tabular}\end{table}
At that degree bound, the classification leaves $15{,}215$ of the
$134{,}421$ pairs for further comparison. Larger Fibonacci moduli and
compatible phases, rather than extrapolation from this table, supply the
degree-10,000 certificate in Section~\ref{sec:certificate}.

\section{Fibonacci matrices, six pieces, and ordering proofs}\label{sec:snakes}
\subsection{From a Farey label to an actual matching count}
A snake graph is a chain of square tiles, each attached to the right of or
above the preceding tile. Shared edges are counted once. A perfect matching
covers every vertex exactly once. The Markov snake associated with a reduced
$0<p/q<1$ is built as follows. Take the lower staircase from $(0,0)$ to
$(q,p)$: at each horizontal coordinate $j$, step right and then up to height
$\lfloor pj/q\rfloor$. Write right steps as $a$ and up steps as $b$.
Write this step sequence as $w_{p/q}=azb$.
Remove its first and last letters; start with one square and replace each
$a$ of $z$ by two added squares to the right and each $b$ by two upward.
The resulting snake has $2(p+q)-3$ tiles.

Write $\mu(w)$ for its number of perfect matchings. The established
Markov matching correspondence gives
\begin{equation}\label{eq:wordcount}
\mu(w_{p/q})=m_{p/q}.
\end{equation}
The matching interpretation originated in the REACH work of 2002--2003.
Musiker's memorandum, dated 27 June 2002, proposed the recursive graph model
\cite{Musiker2002}; Itsara, Musiker, Propp, and Viana's manuscript of
10 January 2003 stated and proved the snake-matching correspondence
\cite[Theorem 3.1]{IMPV2003}. Setting all edge weights to one gives the
ordinary perfect-matching counts. Propp's later exposition, first posted
in 2005, records the broader collaborative development \cite{Propp}.
These original contributions precede the later proofs of Aigner's orderings.

For a modern treatment and the Farey-indexed construction, see
\cite[Section 4.1, Theorem 4.2]{RS} and \cite{CS}.
For example, $w_{2/5}=a^3ba^2b$, its trimmed word is $aabaa$, and the
eleven-tile snake has 194 matchings. Auxiliary rearranged words also specify
snakes, counted by $\mu$; they need not be canonical Markov snakes.

\subsection{Six pieces and two connector states}
Figure~\ref{fig:pieces} fixes the five three-tile pieces and the three
one-square variants of type 6. In a cut between pieces, a matching uses
both yellow connector edges or neither: the cut leaves an even number of
vertices on either side. Denote these states by 1 and 0. At a selected
port remove the two vertices already covered by its connector pair.
Direct counting within the pieces gives
\begin{equation}\label{eq:piececounts}
\begin{array}{c|rrrr}
\text{piece}&00&01&10&11\\\hline
1&5&2&2&1\\2&5&3&3&2\\3&5&2&3&1\\4&5&3&2&1\\5&5&2&2&1\\
6\text{i}&2&1&1&1
\end{array}.
\end{equation}
The state order is incoming, outgoing. The one-port end squares 6ii and
6iii have counts $(2,1)$.

For the ordering surgeries, use a fixed one-ended chop: retain tile triples
$(1,2,3),(5,6,7),\ldots$, with tiles $4,8,\ldots$ providing paired
connectors. A one-square remainder occurs exactly when $p+q$ is even and is
counted with the closed end piece. For every connector sequence $\sigma$,
multiply the applicable row entries in \eqref{eq:piececounts}; then sum
over $\sigma$, with outer ports closed. Each matching determines one
sequence and one internal completion per piece, and gluing reverses the
construction. This proves the counting rule, without an independence
assumption. Equivalently it is a sum of terms $5^{k(\sigma)}3^{j(\sigma)}
2^{\ell(\sigma)}$, where the exponents count factors of the indicated
size. For the $2/5$ snake the piece list $2,1,2$ gives
\[
5^3+5\cdot2\cdot3+3\cdot2\cdot5+3^2=194.
\]

\paperfigure{pieces}{.91}{figures/fig3_pieces.pdf}{The six physical pieces.
Gold edges are paired connectors, magenta marks ports, and dots mark tile
vertices. Two-port counts use the order $00,01,10,11$. The central square
6i has counts $(2,1,1,1)$; the one-port end squares have $(2,1)$.
Types 1 and 5 have equal count rows but different physical orientations.}{htbp}

\Needspace{10\baselineskip}
\subsection{Fibonacci-matrix normalization}
The author proposed the Fibonacci-matrix formulation and normalization
approach developed here. We begin with the comparison of three consecutive
blocks and then apply it to complete products of run blocks.

With $F_0=0,F_1=1$ and $F_{-j}=(-1)^{j+1}F_j$, the basic odd-index identity is
\begin{equation}\label{eq:odd-fibonacci}
F_{2k-1}F_{2k+3}-F_{2k+1}^{\,2}=1.
\end{equation}
For example, $5\cdot34-13^2=1$.
Consider the author's three consecutive Fibonacci blocks:
\begin{equation}\label{eq:fibAB}
\begin{aligned}
A&=\mat{F_{2k+3}}{F_{2k+1}}{F_{2k+1}}{F_{2k-1}},\\
B&=\mat{F_{2k+1}}{F_{2k-1}}{F_{2k-1}}{F_{2k-3}},\\
C&=\mat{F_{2k-1}}{F_{2k-3}}{F_{2k-3}}{F_{2k-5}},\qquad k\ge2.
\end{aligned}
\end{equation}
Applying \eqref{eq:odd-fibonacci} twice gives precisely the upper-left
comparison used in normalization:
\begin{equation}\label{eq:AC-BB}
\begin{aligned}
(AC)_{11}-(B^2)_{11}
&=\bigl(F_{2k+3}F_{2k-1}-F_{2k+1}^2\bigr)\\
&\quad+\bigl(F_{2k+1}F_{2k-3}-F_{2k-1}^2\bigr)=2.
\end{aligned}
\end{equation}
The same identities in the other entries give
\[
AC-B^2=\mat2602,\qquad CA-B^2=\mat2062.
\]
Thus replacing $AC$ or $CA$ by $B^2$ decreases the upper-left entry
even inside a longer product: the surrounding Fibonacci blocks have
nonnegative entries and positive upper-left entries. For $k=3$ this reads
$(AC)_{11}=34\cdot5+13\cdot2=196>194=13^2+5^2=(B^2)_{11}$.

\subsubsection{Run counts and general index shifts}
To apply the same comparison at arbitrary run lengths, index the blocks by
\begin{equation}\label{eq:fibrun}
\mathcal A_t=\mat{F_{2t+3}}{F_{2t+1}}{F_{2t+1}}{F_{2t-1}},
\qquad t\ge0.
\end{equation}
Thus $A=\mathcal A_k$, $B=\mathcal A_{k-1}$ and $C=\mathcal A_{k-2}$
in \eqref{eq:fibAB}. The four boundary counts of a straight block of
$2t+1$ tiles are $F_{2t+3},F_{2t+1},F_{2t+1},F_{2t-1}$:
these follow by conditioning on the first edge of a ladder, giving the
Fibonacci recurrence; at $t=0$ they are $(2,1,1,1)$.
Gluing successive runs with their paired connector states therefore gives,
for $w=a^{h_1}b\cdots a^{h_p}b$ with $h_1\ge1$ and $h_j\ge0$,
\begin{equation}\label{eq:fibword}
\mu(w)=[\mathcal A_{h_1-1}\mathcal A_{h_2}\cdots\mathcal A_{h_p}]_{11}.
\end{equation}
The first run is shortened by the removed initial $a$; the final $b$
closes the other end. Equivalently, a block-index list $(t_1,\ldots,t_p)$
represents $w=a^{t_1+1}ba^{t_2}b\cdots a^{t_p}b$, with
$t_1+\cdots+t_p=q-1$.

Fibonacci addition gives the scalar index-shifting identity
\[
F_{2r+1}F_{2s+1}-F_{2r-1}F_{2s+3}=F_{2(r-s)-2}.
\]
Apply it to the two summands of each product entry to obtain
\begin{equation}\label{eq:runbalance}
\mathcal A_r\mathcal A_s-\mathcal A_{r-1}\mathcal A_{s+1}
=2\mat{F_{2(r-s)-2}}{F_{2(r-s)}}{F_{2(r-s)-4}}{F_{2(r-s)-2}},
\quad r\ge1,\ s\ge0.
\end{equation}
Consequently, whenever two adjacent indices differ by at least two,
moving one unit from the larger to the smaller strictly decreases the
whole product's upper-left entry. The case $r=s+2$ is exactly
\eqref{eq:AC-BB}. The only remaining local comparison has adjacent
indices differing by one; it is an interchange of the two blocks.

\subsubsection{Comparing the surrounding Fibonacci blocks}
For a finite list of block indices, define the ratio of its two open counts by
\[
\rho(u_1,\ldots,u_m)=
\frac{[\mathcal A_{u_1}\cdots\mathcal A_{u_m}]_{21}}
     {[\mathcal A_{u_1}\cdots\mathcal A_{u_m}]_{11}},
\qquad \rho(\varnothing)=0.
\]
All these ratios lie in $[0,1)$. Direct multiplication gives
\begin{equation}\label{eq:fib-ratio}
\rho(t,U)=
\frac{F_{2t+1}+F_{2t-1}\rho(U)}
     {F_{2t+3}+F_{2t+1}\rho(U)}.
\end{equation}
Its right-hand side increases strictly with $\rho(U)$, since
\eqref{eq:odd-fibonacci} gives $\det\mathcal A_t=1$.
Moreover, another application of that identity gives
\[
\frac{F_{2t+1}}{F_{2t+3}}-
\frac{F_{2t+3}+F_{2t+1}}{F_{2t+5}+F_{2t+3}}
=\frac{1}{F_{2t+3}(F_{2t+5}+F_{2t+3})}>0.
\]
Hence $\rho(t+1,U)<\rho(t,V)$ for any two finite tails $U,V$.
Two lists can therefore be compared by cancelling equal initial indices:
at the first unequal pair, the larger index gives the smaller ratio;
an exhausted list has the smaller ratio than any nonempty remainder.

For adjacent blocks in positions $j,j+1$, the outward lists are
$(t_{j-1},\ldots,t_1)$ on the left and $(t_{j+2},\ldots,t_p)$ on the right.
At $r=s+1$, \eqref{eq:runbalance} becomes
\[
\mathcal A_{s+1}\mathcal A_s-\mathcal A_s\mathcal A_{s+1}
=2\mat01{-1}0.
\]
After multiplication by the surrounding blocks, its upper-left entry has
the sign of
\begin{equation}\label{eq:flip}
\rho(t_{j+2},\ldots,t_p)-\rho(t_{j-1},\ldots,t_1).
\end{equation}
Indeed, it equals this difference times twice the positive upper-left
entries of the two surrounding products. This proves the needed
surrounding-block test entirely in the same Fibonacci matrices.

\begin{lemma}[Fibonacci-matrix normalization]\label{lem:normalization}
For coprime positive $p,q$, every word $w=azb$ with $q$ letters $a$ and
$p$ letters $b$ satisfies $\mu(w_{p/q})\le\mu(w)$.
\end{lemma}
\begin{proof}
For $p=1$ there is only the word $a^qb$. Assume $p>1$ and use the
block-index list in \eqref{eq:fibword}. Its prefix discrepancies are
\[
\delta_j=qj-p(1+t_1+\cdots+t_j)\quad(1\le j\le p),
\qquad \delta_0=\delta_p=0.
\]
Changing $(t_j,t_{j+1})$ to $(t_j+1,t_{j+1}-1)$ decreases only
$\delta_j$, by $p$; the reverse change increases only $\delta_j$, by $p$.
We show that an appropriate change always decreases the matching count
until $-p\le\delta_j\le0$ for every $j$.

The sign checks use just a prefix-sum identity. Put $h_1=t_1+1$ and
$h_i=t_i$ for $i>1$, the actual run lengths. Whenever $j-m\ge0$ and
$j+m\le p$,
\begin{equation}\label{eq:prefix-pair}
\delta_{j-m}+\delta_{j+m}
=2\delta_j+p\left(
\sum_{i=j-m+1}^{j}h_i-\sum_{i=j+1}^{j+m}h_i\right).
\end{equation}
In the block indices, the left sum has the extra $1$ precisely when it
includes $t_1$.

\emph{First remove positive discrepancies.}
Choose the rightmost largest $\delta_j>0$ and transfer one unit from
$t_{j+1}$ to $t_j$. Comparison with its two neighboring discrepancies
gives $h_j<q/p<h_{j+1}$; coprimality makes these inequalities strict.
Thus the transfer is allowed and $t_{j+1}\ge t_j+1$; for $j=1$ the
gap is at least two. Gaps of at least two are handled by
\eqref{eq:runbalance}.

If $t_{j+1}=t_j+1$, compare the outward lists. A first unequal pair with
the left index larger would make the parenthesis in
\eqref{eq:prefix-pair} nonnegative: the central difference is $-1$,
the equal outward indices cancel, and the first unequal difference is
at least $1$. This contradicts maximality and the choice of the rightmost
maximum. If the left list were exhausted first, its extra initial $1$
would instead give $\delta_{2j}=2\delta_j>\delta_j$, again impossible
(including simultaneous exhaustion, when $2j=p$).
The left outward ratio is therefore strictly larger than the right one.
Reversing the interchange in \eqref{eq:flip} shows that the selected
transfer strictly decreases the count. It also decreases
$\sum_{j=1}^{p-1}\delta_j$. There are only finitely many nonnegative
block-index lists of sum $q-1$, so this phase ends with all $\delta_j\le0$.

\emph{Then remove discrepancies below $-p$.}
Choose the leftmost smallest $\delta_j<-p$ and transfer one unit from
$t_j$ to $t_{j+1}$. For $j>1$, the neighboring comparisons give
$h_j>q/p>h_{j+1}$; for $j=1$, the inequality $\delta_1<-p$ gives
$t_1>q/p$, while $t_2<q/p$. Thus $t_j\ge t_{j+1}+1$ and the transfer
is allowed. Again a gap of at least two is settled by
\eqref{eq:runbalance}.

In the gap-one case, a first unequal outward pair with the left index
smaller would make the parenthesis in \eqref{eq:prefix-pair} nonpositive,
contradicting minimality and the leftmost choice. If that pair reaches
$t_1$, its extra $1$ instead gives
$\delta_{2j}\le2\delta_j+p<\delta_j$, the same contradiction.
If the right list were exhausted first, the identity would give
$\delta_{2j-p}=2\delta_j+p<\delta_j$.
Simultaneous exhaustion would give $\delta_j=-p$.
Thus the left outward ratio is strictly smaller than the right one,
and \eqref{eq:flip} proves a strict decrease in count.
The changed discrepancy is $\delta_j+p<0$, so positivity is not
reintroduced. This phase increases the bounded sum of discrepancies
by $p$ each time and terminates with $-p\le\delta_j\le0$.

Finally, $\delta_j\equiv qj\pmod p$. For $1\le j<p$, coprimality
leaves exactly one possible value in $[-p,0]$, forcing
\[
1+t_1+\cdots+t_j=\left\lceil\frac{jq}{p}\right\rceil.
\]
These are precisely the canonical run lengths. Every transfer has
decreased the upper-left product entry, proving the assertion.
\end{proof}

For the canonical word, $h_j=\lceil jq/p\rceil-\lceil(j-1)q/p\rceil$.
With $k=1+\lfloor(q-1)/p\rfloor$, the factors are the author's $A,B$
from \eqref{eq:fibAB}, and the end factors are $B$.
For example, $m_{3/8}=[BAB]_{11}$ with $k=3$.
A similar normalization result appears in \cite[Proposition 21]{LPTV};
the proof above is self-contained in the author's Fibonacci matrices.

\subsection{The three Aigner orderings}
Fixed-numerator monotonicity was proved by Rabideau and Schiffler
\cite{RS}; all three orderings were proved by LPTV, Lee--Li--Rabideau--Schiffler,
and McShane \cite{LPTV,LLRS,McShane}. The author's Fibonacci matrices prove normalization and the fixed-numerator
ordering. His six pieces prove the remaining fixed-sum comparison and
the fixed-denominator ordering, using normalization to return to a
canonical Markov snake.
\begin{theorem}[Established monotonicities]\label{thm:aigner}
For $i>0$, whenever both fractions are reduced and lie in $(0,1)$,
\begin{align*}
m_{p/q}&>m_{(p+i)/(q-i)}&&\text{(fixed sum)},\\
m_{p/q}&<m_{p/(q+i)}&&\text{(fixed numerator)},\\
m_{p/q}&<m_{(p+i)/q}&&\text{(fixed denominator)}.
\end{align*}
\end{theorem}
\Needspace{6\baselineskip}
\subsubsection{Fixed numerator: Fibonacci matrices}
\begin{proof}
Fibonacci recurrence gives, for $t\ge1$,
\[
\mathcal A_t-\mathcal A_{t-1}=\mat{F_{2t+2}}{F_{2t}}{F_{2t}}{F_{2t-2}}.
\]
All entries are nonnegative and the upper-left is positive. Start with
$w_{p/(q+i)}$ and delete $i$ internal letters $a$, retaining the first.
Each deletion changes one factor $\mathcal A_t$ to $\mathcal A_{t-1}$ with $t\ge1$.
Surrounding factors are positive, so the matching count strictly falls.
The resulting word ends at $(q,p)$; normalization gives
$m_{p/q}\le\mu(w_*)<m_{p/(q+i)}$.
\end{proof}

\Needspace{6\baselineskip}
\subsubsection{Fixed sum: six pieces}
\begin{proof}
At the same physical cuts, the changes $2\to3$ or $4$, then $3$ or
$4\to5$, increase no entry of \eqref{eq:piececounts}; the changed factors
are $3\to2$ or $2\to1$. Rotation $5\leftrightarrow1$ preserves the row.
Selecting the changed connector and no others exhibits a strictly smaller
positive summand whenever an equal-direction join becomes unequal.

The trimmed canonical word begins and ends with $a$, contains no $bb$,
and has $q-p-1$ equal joins, all $aa$. At its rightmost equal join,
interchange $a,b$ strictly to the right. That suffix is alternating, so
only the chosen join changes. Exactly one prescribed piece changes by
the stated rules, while any rotated pieces keep their rows. Each surgery
strictly decreases the count. Odd-numbered operations replace one
horizontal step by a vertical step in net; even-numbered operations keep
the totals. After $2i$ operations the endpoint is $(q-i,p+i)$.
There are enough joins because $p+i<q-i$.
For the resulting auxiliary word $w_*$, normalization gives
$m_{(p+i)/(q-i)}\le\mu(w_*)<m_{p/q}$.
A similar tail comparison appears in \cite[Proposition 22]{LPTV};
here the comparison is proved using the author's six physical pieces.
\end{proof}

\paperfigure{surgery}{.98}{figures/fig4_surgery.pdf}{Fixed-sum surgery on
the same five pieces. The canonical $2/9$ snake has 9077 matchings; after
two changes the auxiliary snake has 7661; normalization gives the $3/8$
snake with 7561. The intermediate first change, not shown, has 8263.
Gold pairs mark cuts and teal dots the starting corners.}{htbp}

\Needspace{6\baselineskip}
\subsubsection{Fixed denominator: six pieces}
\begin{proof}
For the fixed-denominator comparison, refine the same six-piece chop into
single-square pieces of type 6, retaining odd-numbered tiles and using the
even tiles as paired connectors. A retained square has counts
$(2,1,1,1)$ for opposite ports and $(2,1,1,0)$ for adjacent ports.
The zero forbids covering their common corner twice. Summing an intervening
state regroups these squares into the original three-tile pieces.

Insert one internal $b$, adding two vertical squares. The affected local
counts are the following complete table, with outside ports fixed:
\[
\begin{array}{c|rrrr|rrrr}
&\multicolumn{4}{c|}{\text{before}}&\multicolumn{4}{c}{\text{after}}\\
\text{directions}&00&01&10&11&00&01&10&11\\\hline
a,a&2&1&1&1&5&2&2&1\\
b,b&2&1&1&1&5&3&3&2\\
a,b&2&1&1&0&5&3&2&1\\
b,a&2&1&1&0&5&2&3&1
\end{array}.
\]
The endpoint caps have the corresponding rows with an outer port closed;
the empty trimmed word has the increase $2\to5$. No outside count falls,
and the all-zero choice witnesses a strict increase. Thus the two added
squares compensate for every changed direction.

Starting from $w_{(p+i)/q}$, delete $i$ internal $b$'s and reverse this
comparison. At least $i$ are available. Normalizing the resulting word
to $(q,p)$ proves $m_{p/q}\le\mu(w_*)<m_{(p+i)/q}$.
\end{proof}

\subsection{Folding an actual snake at its center}
The same local counts also compare families sharing a long initial sequence
of pieces. Represent the four counts by
\[
R_1=R_5=\mat5221,\quad R_2=\mat5332,\quad
R_3=\mat5231,\quad R_4=\mat5321.
\]
Attaching piece $i$ to an open-count row $(x,y)$ replaces it by $(x,y)R_i$.
This is the sum over the common connector state, not an additional
assumption about matchings.

For a helm, use the symmetric central chop: retain the middle square as
6i and group retained squares in pairs outward on each side. For odd/odd
$p,q$, each half has $(p+q-2)/2$ retained squares. If this number is odd,
one square remains at each outer end, giving pieces 6ii and 6iii with
initial counts $(2,1)$. Otherwise the half starts at $(1,0)$ and consists
of complete three-tile pieces. This repartition requires rebuilding the
piece list; one cannot move a cut and keep its old boundary counts.

\begin{proposition}[Folded matching counts]\label{prop:fold}
For a reduced $0<p<q$, let $(x,y)$ be the open counts of one reflected
half under the central chop. If $p,q$ are odd, then
\begin{equation}\label{eq:fold}
m_{p/q}=2x^2+2xy+y^2=(x+y)^2+x^2.
\end{equation}
If $p+q$ is odd, then $m_{p/q}=x^2+y^2$.
In either case $\gcd(x,y)=1$; a nonempty half has positive counts.
\end{proposition}
\begin{proof}
The trimmed staircase sequence is a palindrome: for $0<j<q$,
$\lfloor p(q-j)/q\rfloor=p-1-\lfloor pj/q\rfloor$.
For odd/odd labels the two halves meet at an opposite-port central square,
whose four counts are $2,1,1,1$. The reflected halves contribute
$x^2,xy,yx,y^2$, giving \eqref{eq:fold}. For opposite parities they meet
across a single connector and must use its same state, giving $x^2+y^2$.
Every full piece table and every exposed-square table has determinant
$\pm1$, so its integral inverse preserves the gcd of an open row.
Starting at $(1,0)$ proves primitivity. The first square gives $(2,1)$,
and every subsequent permitted table preserves positivity.
\end{proof}
The seed $1/1$ consists only of its central square. The two examples in
Figure~\ref{fig:centre} give
$m_{1/3}=2\cdot2^2+2\cdot2\cdot1+1^2=13$ and
$m_{1/5}=2\cdot5^2+2\cdot5\cdot3+3^2=89$.
\paperfigure{centre}{.96}{figures/fig5_centred_helm.pdf}{Central and end
pieces in actual helms. At $1/3$, central square 6i has the end squares
6ii and 6iii as its halves, with counts $(2,1)$. At $1/5$, each half is a
type-2 triple with counts $(5,3)$. Folding produces 13 and 89.}{htbp}

\subsection{A common prefix leaves one quadratic comparison}
Two folded graphs with the same outer boundary convention may share a
prefix with open counts $(x,y)$. Sum over all remaining states, leaving
that cut open. The two centers give positive definite symmetric tables
$G,\widetilde G$ with determinant one and nonnegative off-diagonal entries.
For a helm they have the form $SQS^{\mathsf T}$ with $Q=\mat2111$;
for opposite-parity labels they have form $SS^{\mathsf T}$.
Thus
\begin{equation}\label{eq:quadratic}
m-\widetilde m=\alpha x^2+2\beta xy+\gamma y^2,
\qquad G-\widetilde G=\mat\alpha\beta\beta\gamma.
\end{equation}
\begin{proposition}[At most one primitive common prefix]\label{prop:quadratic}
For a nonempty common part and $G\ne\widetilde G$, equality requires
$\alpha\gamma<0$ and $\beta^2-\alpha\gamma$ to be an integer square.
There is then at most one primitive positive row $(x,y)$ giving equality.
That row must still arise from both actual prescribed snakes.
\end{proposition}
\begin{proof}
A center table $\mat a b b c$ has $ac-b^2=1$ and $b\ge0$.
If its two diagonal differences from another table have the same weak
sign, then the difference of $b=\sqrt{ac-1}$ has that sign too. A nonzero
difference cannot vanish at a positive row. Opposite diagonal signs are
therefore necessary. The resulting quadratic in $y/x$ has one positive
root. An integer zero obeys
$(\gamma y+\beta x)^2=(\beta^2-\alpha\gamma)x^2$;
a rational square root of an integer is integral. A positive rational
root has only one primitive positive representative.
\end{proof}

For an empty prefix, test its actual boundary row. If $G=\widetilde G$,
the criterion supplies no exclusion. Equal count tables do not certify
equal physical graphs: types 1 and 5 already show why orientations and the
prescribed sequence of horizontal and vertical steps must be retained.

A useful uniform exclusion follows directly modulo three. The physical
piece tables satisfy $R_iQR_i^{\mathsf T}\equiv Q\pmod3$, whereas a
single retained square gives $-Q$. A helm tail with $d$ retained squares
therefore has center table $(-1)^dQ\pmod3$. Opposite parities give a
nonzero difference at every primitive row because the discriminant of $Q$
is $-1$, a nonsquare modulo three. For equal parity and nonzero difference,
let $h=\min_{i,j}v_3((G-\widetilde G)_{ij})$ and write
$3^{-h}(G-\widetilde G)=\mat\alpha\beta\beta\gamma$.
Then $h\ge1$. Expanding the equal determinants and reducing modulo three
gives $\gamma\equiv\alpha+\beta$; the normalized discriminant is one or
two modulo three. If it is two, every primitive shared row has count
difference of valuation exactly $h$. These are exclusions for specified
tails with arbitrary actual common prefixes, not a classification of all
possible snake-graph collisions.

\section{Equal-degree separation and unequal-degree windows}\label{sec:windows}
\subsection{A complete result at each fixed degree}
We first use the established fixed-sum, fixed-numerator and fixed-denominator
orderings of Markov numbers. Section~\ref{sec:snakes} proves them by
matching counts and records their earlier sources.
\begin{theorem}[Equal-degree unicity]\label{thm:equaldegree}
Distinct canonical integer-phase marks of the same Meridian degree have
different maxima. The marks may belong to the same or to different Meridians.
\end{theorem}
\begin{proof}
For $D\ge4$, Lemma~\ref{lem:dictionary} partitions the labels into three
classes. Helms $r/s$ have fixed sum $D$; near-helms $r/D,s/D$ have fixed
denominator $D$; outer phases have fixed numerator $D$. Each class is
strictly ordered by its corresponding monotonicity, and the dictionary
ensures that different marks have different labels.

The largest helm is $m_{1/(D-1)}$. The near-helm extrema are
$m_{1/D},m_{(D-1)/D}$; the smallest outer value is $m_{D/(D+1)}$.
They are separated by
\[
m_{1/(D-1)}<m_{1/D},\qquad
m_{(D-1)/D}<m_{(D-1)/(D+1)}<m_{D/(D+1)}.
\]
The intermediate fraction is reduced because $D$ is even. The first two
inequalities hold at fixed numerator and the last at fixed denominator.
For $D=2$, the unique seed gives $2,5$ and then the increasing family
$m_{2/(2n-1)}$ for $n\ge2$, starting at 29. These values are also distinct.
\end{proof}
Thus the remaining Meridian comparison has unequal degrees. To bound it,
we need exact leading terms and an explicit positive remainder.

\subsection{From Fibonacci blocks to a Meridian profile}
The ordering argument above uses the Fibonacci and six-piece comparisons
from Section~\ref{sec:snakes}. We now use the same run matrices to bound
growth.
Put $\rho=(3+\sqrt5)/2$ and $\lambda=\log\rho$.
The odd-index Fibonacci formula extends \eqref{eq:fibrun} to every real $t$:
\begin{equation}\label{eq:fibpositive}
\mathcal A_t=\frac1{\sqrt5}\left[
\rho^{t-1/2}\mat{\rho^2}{\rho}{\rho}{1}
+\rho^{-t+1/2}\mat{\rho^{-2}}{\rho^{-1}}{\rho^{-1}}{1}
\right].
\end{equation}
For integer $t$, its entries are exactly
$F_{2t+3},F_{2t+1},F_{2t+1},F_{2t-1}$, including negative odd indices.
Each displayed matrix is the outer product of a positive column with
itself: respectively $(\rho,1)^{\mathsf T}$ and
$(\rho^{-1},1)^{\mathsf T}$. Thus every choice of terms in a product has
a positive contribution to its upper-left entry.

Let the helm counts be $(r,s)$ and $D=r+s$. The phase dictionary and the
run-count formula \eqref{eq:fibword} give, for every integer $n\ge2$,
\[
M_\alpha(n)=m_{D/((n-1)D+r)}.
\]
The first run index is $n-1$; each later index is
$n-1+\lceil jr/D\rceil-\lceil(j-1)r/D\rceil$.
Consequently the full real profile is
\begin{equation}\label{eq:meridianfib}
M_\alpha(x)=\left[
\mathcal A_{x-1}\prod_{j=2}^{D}
\mathcal A_{x-1+\lceil jr/D\rceil-\lceil(j-1)r/D\rceil}
\right]_{11}.
\end{equation}
To justify the extension from integers to reals, observe that both sides
are finite Laurent polynomials in $\rho^x$. For the left side this follows
from the seed formula and the polynomial recurrence \eqref{eq:extend};
for the right side it follows from \eqref{eq:fibpositive}. Their difference
vanishes at every $x=n\ge2$. Multiplying by a sufficiently large power of
$\rho^x$ gives a polynomial with infinitely many roots, so it is zero.
For $M_\alpha(-x)$, replace $r$ by $s$ in the right side of
\eqref{eq:meridianfib}; the negative-arm dictionary gives the same argument.
For example, the seed has $D=2,r=s=1$ and
$M_1(x)=[\mathcal A_{x-1}^{\,2}]_{11}$, giving $2,5,29,194,\ldots$.

\begin{proposition}[Laurent profile]\label{prop:laurent}
For helm counts $(r,s)$, degree $D=r+s$, and $t=(r-s)/2$,
\begin{equation}\label{eq:laurent}
M_\alpha(x)=\sum_{j=-D,-D+2,\ldots,D}c_j\rho^{jx},\quad
c_j\ge0,\quad c_{\sigma D}=\frac13(9/5)^{D/2}\rho^{\sigma t}.
\end{equation}
The logarithm is strictly convex, and the real profile has one minimum.
\end{proposition}
\begin{proof}
Expand the $D$ Fibonacci factors in \eqref{eq:meridianfib} using
\eqref{eq:fibpositive}. Each factor supplies one power $\rho^x$ or
$\rho^{-x}$, with positive coefficients. This gives the stated exponents
and coefficient signs.

The run indices sum to $Dx+r-D-1$. Selecting the first term in every
factor gives the upper-left entry
\[
\frac{\rho^{Dx+r-D-1-D/2}\rho^2(3\rho)^{D-1}}{(\sqrt5)^D}
=\frac13(9/5)^{D/2}\rho^{Dx+(r-s)/2},
\]
because $\rho^2+1=3\rho$. Selecting every second term gives the other
extreme coefficient. The second derivative of the logarithm is
$\lambda^2$ times the variance of the exponents under their positive
normalized weights. Both extremes occur, so that variance is positive;
they also force growth at both ends.
\end{proof}

\begin{lemma}[Uniform Fibonacci-block remainder]\label{lem:tail}
For a Meridian of degree $D$, helm counts $(r,s)$, $n\ge0$ and
$\sigma=\pm1$,
\begin{equation}\label{eq:tail}
M_\alpha(\sigma n)
=\frac13(9/5)^{D/2}\rho^{\sigma(r-s)/2}\rho^{Dn}
 (1+\epsilon_{\alpha,\sigma}(n)),
\qquad
0\le\epsilon_{\alpha,\sigma}(n)\le(1+\rho^{1-2n})^D-1.
\end{equation}
\end{lemma}
\begin{proof}
Use \eqref{eq:meridianfib}, replacing $r$ by $s$ on the negative arm.
Every block index is either $n-1$ or $n$. Call the first and second
outer products in \eqref{eq:fibpositive} the $+$ and $-$ choices.
When two neighboring columns are multiplied, their inner products are
\[
\begin{array}{c|cc}
 &+&-\\\hline
+&3\rho&2\\
-&2&3/\rho
\end{array}.
\]
Relative to the all-$+$ choice, a mixed join has factor
$2/(3\rho)<\rho^{-1}$, and a $--$ join has factor $\rho^{-2}$.
At either outside boundary a minus choice has factor $\rho^{-2}$,
which is also at most $\rho^{-1}$. Each selected minus block touches two
joins or boundaries. Thus $k$ minus choices reduce these column and
boundary factors by at least $\rho^{-2k}$.

At a block of index $t$, replacing the scalar coefficient of the plus
term by that of the minus term multiplies it by $\rho^{1-2t}$.
Since $t\ge n-1$, the complete relative contribution of any specified
$k$ minus choices is at most
$\rho^{-2k}(\rho^{3-2n})^k=\rho^{k(1-2n)}$.
Sum this bound over all nonempty subsets of the $D$ positions.
The binomial theorem gives the displayed remainder bound.
\end{proof}

\subsection{A finite rectangle depending only on the degrees}
\begin{theorem}[Unequal-degree collision window]\label{thm:window}
Let $D_\alpha\ne D_\beta$, and define
\[
\begin{gathered}
m=\frac{|D_\alpha-D_\beta|}{2},\qquad E=\max(D_\alpha,D_\beta),\\
h=\min\{j\in\Z_{\ge0}:\rho^j\ge E\},\qquad N=3m+h+3,\qquad T=E(N+2).
\end{gathered}
\]
An integer equality $M_\alpha(x)=M_\beta(y)$ requires
\begin{equation}\label{eq:window}
|x|\le\left\lceil\frac T{D_\alpha}\right\rceil,\qquad
|y|\le\left\lceil\frac T{D_\beta}\right\rceil,
\qquad M_\alpha(x)<\rho^T/3.
\end{equation}
The seed still uses only nonnegative phases.
\end{theorem}
\begin{proof}
The degrees are even, so $m$ is a positive integer. First,
\begin{equation}\label{eq:leadinggap}
|m\log(9/5)-j\log\rho|>\frac1{81^m+1}\qquad(j\in\Z).
\end{equation}
Choose $j_0\ge0$ with $1<(9/5)^m\rho^{-j_0}<\rho$; equality at an
endpoint is impossible by taking the field norm. The positive algebraic
integers $9^m-5^m\rho^{j_0}$ and $5^m\rho^{j_0+1}-9^m$ have nonzero
integer norms and conjugates of absolute value below $9^m$. Each is
therefore greater than $9^{-m}$. Dividing by the appropriate positive
denominators makes both adjacent multiplicative gaps greater than $81^{-m}$.
The inequality $\log(1+u)>u/(1+u)$ gives \eqref{eq:leadinggap}; all other
integers $j$ are farther away.

At phases $x=\sigma n$, $y=\tau n'$, the leading logarithms differ by
\[
\frac{D_\alpha-D_\beta}{2}\log(9/5)
+(D_\alpha n-D_\beta n'+\sigma t_\alpha-\tau t_\beta)\log\rho.
\]
The coefficient of $\log\rho$ is integral. Put $r_m=(81^m+1)^{-1}$.
Since $E\le\rho^h$, $\rho^6>81$ and $\rho^5>5$,
\[
E\rho^{1-2N}\le\rho^{-6m-5}
<\frac1{2\cdot81^m+3}=\frac{r_m}{r_m+2}.
\]
For a positive integer $g$ and $u\ge0$ with $gu<1$, the elementary bound
$(1+u)^g\le\sum_{j\ge0}(gu)^j=(1-gu)^{-1}$ makes each relative
remainder in Lemma~\ref{lem:tail} smaller than $r_m/2$ when its phase
magnitude is at least $N$. Their logarithmic corrections cannot cancel
\eqref{eq:leadinggap}. At least one collision phase therefore has magnitude
less than $N$.

The leading coefficient of $M_\alpha$ lies strictly between
$\rho^{-D_\alpha}/3$ and $\rho^{D_\alpha}/3$: use
$|t_\alpha|<D_\alpha/2$ and $1<3/\sqrt5<\sqrt\rho$ in
\eqref{eq:laurent}. Lemma~\ref{lem:tail}, with
$1+\rho^{1-2N}<\rho$, gives
\[
M_\alpha(\pm N)<\rho^{D_\alpha(N+2)}/3\le\rho^T/3.
\]
The same bound holds for $M_\beta$. Convexity bounds the value at any
phase inside either finite strip by its endpoint values, so the common
value is below $\rho^T/3$. Positivity also gives
$M_\alpha(\sigma n)>\rho^{D_\alpha(n-1)}/3$ and the corresponding
bound for $M_\beta(\tau n')$. Comparing the upper and lower bounds yields
$n<1+T/D_\alpha$ and $n'<1+T/D_\beta$, hence the integer ceilings in
\eqref{eq:window}.
\end{proof}

This theorem bounds the remaining candidates; it does not assert that any
candidate collides. It also does not bound the degrees of a hypothetical
collision. The next section supplies a different finite reduction, expressed
in Farey numerators and denominators rather than Meridian phases.

\section{Corridor walls and numerator--denominator windows}\label{sec:corridors}
\subsection{A second way to travel through the same tree}
The corridor observation groups the walls between neighboring phasors.
After an initial entrance, a wall follows a fixed-numerator family
\[
m_{p/(q_0+np)},\qquad n\ge0.
\]
Both Meridian and phasor edges occur in such a route. Their common law is
the advance $q\mapsto q+p$, not a rule that distinguishes the two edge colors.
For the $5\to13$ phasor-capped corridor (equivalently, the
$1/2\to1/3$ phasor-capped corridor), the fixed-numerator portions are
$3/(4+3n)$ and $3/(5+3n)$, tending to the historical coordinate $c=1/3$.
The first wall begins
\[
169\xrightarrow{\rm phasor}2897\xrightarrow{\rm Meridian}51641
\xrightarrow{\rm phasor}925765\longrightarrow\cdots,
\]
and the other begins $433,7561,135137,2423525,\ldots$ with the opposite
edge alternation.

Corridor role and edge color must be kept separate. With corridor-wall
travel designated \emph{standard} and a new entrance \emph{exotic}, the
two entry routes here are
\[
5\xrightarrow{\rm exotic}29\xrightarrow{\rm standard}433
\xrightarrow{\rm standard}7561\longrightarrow\cdots,
\qquad
13\xrightarrow{\rm exotic}169\xrightarrow{\rm standard}2897
\longrightarrow\cdots.
\]
Both exotic entrances are Meridian edges. In the first route the initial
standard step $29\to433$ changes the numerator from two to three; the
fixed-numerator formula starts at $433$. Thus excluding the concave ceiling
arc from a wall's recurrence does not move the exotic entrance to that arc.
The graph and its actual depth \eqref{eq:depth} are unchanged.

\subsection{The exact recurrence behind the observed regularity}
The same Fibonacci run blocks give the corridor recurrence directly.
For a reduced label $0<p/q<1$, the successive horizontal run lengths are
$\lceil jq/p\rceil-\lceil(j-1)q/p\rceil$. Equation~\eqref{eq:fibword}
therefore reads
\begin{equation}\label{eq:corridorfib}
m_{p/q}=\left[
\mathcal A_{\lceil q/p\rceil-1}
\prod_{j=2}^{p}
\mathcal A_{\lceil jq/p\rceil-\lceil(j-1)q/p\rceil}
\right]_{11}.
\end{equation}
The shortened first run is the boundary convention already used for the
six-piece matching count. For example,
$m_{3/4}=[\mathcal A_1^3]_{11}=169$ and
$m_{3/7}=[\mathcal A_2^3]_{11}=2897$.

Replacing $q$ by $q_0+np$ adds exactly $n$ to each of the $p$ block indices.
In the positive expansion \eqref{eq:fibpositive}, each plus choice
contributes $\rho^n$ and each minus choice contributes $\rho^{-n}$.
Grouping the terms by the number of minus choices gives
\begin{equation}\label{eq:corridorexact}
m_{p/(q_0+np)}=\sum_{j=0}^{p}c_{p,q_0,j}\rho^{(p-2j)n},
\qquad c_{p,q_0,j}>0.
\end{equation}
Every mode occurs. The least order of a constant-coefficient recurrence
is therefore $p+1$, with characteristic polynomial
\[
\prod_{j=0}^{p}(X-\rho^{p-2j}).
\]
Pairing conjugate roots shows that its coefficients are integers.
For $p=3$ the polynomial is
$(X^2-18X+1)(X^2-3X+1)$, so either wall of this corridor satisfies
\begin{equation}\label{eq:phasorcappedcorridor}
m_{3/(q+12)}=21m_{3/(q+9)}-56m_{3/(q+6)}
              +21m_{3/(q+3)}-m_{3/q}.
\end{equation}
This equality holds at every step, for both colors of edge.

The exact regularity is a shared recurrence, not a constant output ratio.
The positive spectral sum gives strict log-convexity, hence
\[
\log_{10}\frac{m_{p/(q_0+(n+1)p)}}{m_{p/(q_0+np)}}
\nearrow p\log_{10}\rho.
\]
The small deviation is retained in the collision argument, rather than
discarded as an asymptotic error. Figure~\ref{fig:corridor} shows both
the geometric walls and that deviation.
\paperfigure{corridor}{.96}{figures/corridor_growth.pdf}{The two fixed-numerator
walls of the $5\to13$ phasor-capped corridor
($1/2\to1/3$ in fraction labels). The concave ceiling arc is omitted from this
recurrence illustration. Both walls obey \eqref{eq:phasorcappedcorridor}. In the
lower panel, the positive difference between $3\log_{10}\rho$ and the
actual logarithmic increment decreases at every step. Squares denote
Meridian increments and circles phasor increments. The values are exact
integers; only the plotted curves and logarithms are numerical.}{tbp}

\subsection{A positive correction with a uniform bound}
The sum of the block indices in \eqref{eq:corridorfib} is $q-1$.
Selecting every plus term in \eqref{eq:fibpositive} therefore gives
$3^{p-1}\rho^{q+p/2}/(\sqrt5)^p$ and hence
\begin{equation}\label{eq:corridorleading}
3m_{p/q}=
\left(\frac3{\sqrt5}\right)^p
\left(\frac{1+\sqrt5}{2}\right)^{2q+p}
(1+\varepsilon_{p,q}),
\end{equation}
where
\begin{equation}\label{eq:corridorerror}
0<\varepsilon_{p,q}\le
\left(1+\rho^{-2\lfloor q/p\rfloor}\right)^p-1.
\end{equation}
For $p>1$, coprimality implies that $q/p$ is not an integer.
Every block index in \eqref{eq:corridorfib}, including the shortened first
one, is at least $\lfloor q/p\rfloor$. The column and boundary comparison
in Lemma~\ref{lem:tail} bounds a specified set of $k$ minus choices by
$\rho^{-k}(\rho^{-2\lfloor q/p\rfloor})^k$, which is no larger than
$(\rho^{-2\lfloor q/p\rfloor})^k$. Summing over all nonempty subsets
proves \eqref{eq:corridorerror}. For $p=1$, the single entry
$[\mathcal A_{q-1}]_{11}=F_{2q+1}$ has relative correction
$\rho^{-2q-1}<\rho^{-2q}$, giving the same bound.
This estimate is independent of the remainder class of $q$ modulo $p$.

Along a fixed wall the correction decreases strictly to zero. Consequently
its logarithmic deviations telescope exactly:
\begin{equation}\label{eq:telescoping}
\begin{split}
\sum_{k=0}^{n-1}\left[
p\log\rho-\log\frac{m_{p/(q+(k+1)p)}}{m_{p/(q+kp)}}\right]
=\log\frac{1+\varepsilon_{p,q}}{1+\varepsilon_{p,q+np}}.
\end{split}
\end{equation}
Thus there is no accumulated error proportional to the path length.
For a route changing corridors, subtraction of the endpoint formula still
telescopes, but monotone decay is claimed only within a fixed wall.

\begin{theorem}[Necessary correction gap]\label{thm:corridorgap}
If $p\ne p'$ and $m_{p/q}=m_{p'/q'}$ for reduced labels, then
\begin{equation}\label{eq:correctiongap}
\frac{|\varepsilon_{p,q}-\varepsilon_{p',q'}|}
{1+\min(\varepsilon_{p,q},\varepsilon_{p',q'})}
>9^{-|p-p'|}.
\end{equation}
\end{theorem}
\begin{proof}
Assume $p>p'$. The ratio of the leading terms is
\[
R=\left(\frac{3(1+\sqrt5)}{2\sqrt5}\right)^{p-p'}\rho^{q-q'}.
\]
Its quadratic-field norm is $(9/5)^{p-p'}$, so $R\ne1$.
The number $(\sqrt5)^{p-p'}(R-1)$ is an algebraic integer, because the
powers of $(1+\sqrt5)/2$ and $\rho$ are units. Its nonzero norm gives
\[
|(R-1)(\overline R-1)|\ge5^{-(p-p')},\qquad
\overline R=(9/5)^{p-p'}/R>0.
\]
Put $\eta=\max(R,R^{-1})-1$. If $R\ge1$, then
$|R-1|=\eta$ and $|\overline R-1|<(9/5)^{p-p'}$.
If $R<1$, their product is
$\eta((9/5)^{p-p'}-1/(1+\eta))<\eta(9/5)^{p-p'}$.
Either case forces $\eta>9^{-(p-p')}$.
At equality of the Markov values,
$R=(1+\varepsilon_{p',q'})/(1+\varepsilon_{p,q})$,
so $\eta$ is precisely the left side of \eqref{eq:correctiongap}.
\end{proof}

\Needspace{13\baselineskip}
\subsection{The corridor collision window}
\begin{theorem}[Numerator--denominator window]\label{thm:corridorwindow}
Let $p\ne p'$, $P=\max(p,p')$, and let $K$ be the least nonnegative integer
satisfying
\begin{equation}\label{eq:K}
\rho^{2K}>P(9^{|p-p'|}+1).
\end{equation}
Every equality $m_{p/q}=m_{p'/q'}$ requires
\begin{equation}\label{eq:corridorwindow}
\max(q,q')\le P(K+1)-1.
\end{equation}
For bounded numerators a simpler, weaker consequence is
$\max(q,q')\le2P^2+P-1$.
\end{theorem}
\begin{proof}
If both quotient floors are at least $K$, then
$P\rho^{-2K}<1/(9^{|p-p'|}+1)$.
The elementary estimate $(1+u)^p\le(1-pu)^{-1}$ for $pu<1$
makes both corrections strictly smaller than $9^{-|p-p'|}$, contradicting
Theorem~\ref{thm:corridorgap}. Thus one denominator, say $q$, is at most
$Kp-1$.

The Fibonacci formula \eqref{eq:fibpositive} gives the entrywise bound
$\mathcal A_t\le\rho^t\mathcal A_0$ for every integer $t\ge0$.
Products preserve that bound, and $\mathcal A_0=\mat2111$ has operator
norm $\rho$. Since the indices sum to $q-1$, \eqref{eq:corridorfib} gives
$m_{p/q}\le\rho^{q-1}[\mathcal A_0^p]_{11}\le\rho^{q+p-1}$.
Together with the positive leading term, this yields
\[
\frac13\rho^{q'}<m_{p'/q'}=m_{p/q}\le\rho^{q+p-1}.
\]
Now $3<\rho^2$ implies $q'<q+p+1$. The denominators are integers,
so $q'\le q+p$.
It follows that both denominators are at most $P(K+1)-1$.
For the simpler bound it suffices to use $K=2P$:
$\rho^{4P}>36^P>P(9^{P-1}+1)$ for $P\ge2$, and $|p-p'|\le P-1$.
\end{proof}

For example, numerators at most 64 permit $K=75$, so every remaining
comparison lies at denominators at most 4863. With $P=64$ and numerator
difference five, $K=8$ gives 575. These are bounds on candidates, not new
numerical verification claims.

Theorem~\ref{thm:equaldegree} first discards equal Meridian degrees.
For the rest, the phase rectangle \eqref{eq:window} and denominator cap
\eqref{eq:corridorwindow} can be imposed together through the dictionary
\eqref{eq:degree-from-label}. Fixed-numerator ordering already separates
all labels with $p=p'$. What remains is a comparison of different
numerators and degrees inside their joint windows. Neither numerator nor
degree is globally bounded by these theorems, so this is not yet a finite
reduction of the entire unicity conjecture.

\section{All-phase verification through degree 10,000}\label{sec:certificate}
\begin{theorem}[Degree-10,000 separation]\label{thm:degreebound}
Among canonical Meridians of Laurent degree at most $10{,}000$, distinct
canonical integer-phase marks have distinct maxima. There are exactly
$5{,}067{,}077$ Meridians in this family.
\end{theorem}
The computational part separates different Meridians at all integer phases.
The fixed-degree theorem also separates marks on a single Meridian, so the
two conclusions combine as stated. The bound is on \emph{degree}, not on the
size of a Markov number, and it does not exclude a competitor of higher degree.

\subsection{Why a finite residue test covers infinitely many phases}
For a period $T$, define the complete image
\[
\mathcal R_\alpha(T)=\{M_\alpha(x)\bmod q(T):0\le x<T\}.
\]
Theorem~\ref{thm:period} makes this the image at \emph{every} integer phase.
Disjoint images therefore separate two entire Meridians. If images overlap
for several periods, a true equality must use compatible phases in all of
them. Define the witness relation
\[
W_T(\alpha,\beta)=\{(u,v)\in(\Z/T\Z)^2:
M_\alpha(u)\equiv M_\beta(v)\pmod{q(T)}\}.
\]
\begin{proposition}[Compatible witnesses]\label{prop:witnesses}
Equality of two integer values requires one witness in each selected
$W_T$, with first coordinates agreeing modulo every pairwise gcd of the
periods, and second coordinates agreeing in the same way. If no compatible
choice exists, the two Meridians are disjoint at all integer phases.
\end{proposition}
\begin{proof}
A true equality uses the same integers $x,y$ in every modulus and hence
supplies the required residues. Conversely, the generalized Chinese
remainder theorem lifts compatible coordinates to a phase pair modulo the
least common multiple. This converse concerns modular witnesses only;
it does not imply equality of the full values.
\end{proof}
The moduli need not be independent. In particular, the periods $36,38,40$
are all even, so contradictory parity requirements alone can exclude a
pair that survives each separate image test.

\subsection{Complete inventory and the final exclusion}
\begin{proof}[Proof of Theorem~\ref{thm:degreebound}]
Proposition~\ref{prop:helm} identifies the inventory with coprime positive
odd pairs $r\le s$, $r+s\le10{,}000$. It contains $5{,}067{,}077$
Meridians and $12{,}837{,}632{,}128{,}426$ unordered pairs.
The producer enumerates the count-vector address tree; an independent
checker enumerates the coprime pairs directly and compares the inventories.
The child degree is $2|k|D\pm(|v|-|u|)>D$, where $|u|,|v|$ are the
endpoint word lengths. This gives finite exhaustive index ranges.

Every one of the 36 phase residues of every Meridian is evaluated modulo
$q(36)$. Equal-residue grouping lists all pairs whose images intersect;
its complement is excluded at once. Periods 38 and 40 are then evaluated
on every endpoint of the preceding survivor sets. The complete image
tests leave 87 pairs. For each of them, project every full witness relation
onto the four parity pairs $(u\bmod2,v\bmod2)$. The three projected sets
have empty intersection in all 87 cases. Proposition~\ref{prop:witnesses}
therefore excludes every pair of different Meridians at every integer
phase. Theorem~\ref{thm:equaldegree} also excludes different marks within
each individual Meridian, completing the statement.
\end{proof}

\begin{table}[htbp]\centering
\caption{Complete cumulative survivor counts from the archived certificates.
``Images'' forgets meeting phases; ``phases'' also imposes compatibility.
Survivors are modular coincidences, not integer collisions.}
\label{tab:degreecert}
\begin{tabular}{lrr}\toprule
Tests retained&$D\le2{,}000$&$D\le10{,}000$\\\midrule
36: images&7,121&320,755\\
36, 38: images&612&17,427\\
36, 38: phases&2&2,052\\
36, 38, 40: images&0&87\\
36, 38, 40: phases&\textbf{0}&\textbf{0}\\
36, 38, 40, 42: images&---&1\\
36, 38, 40, 42, 44: images&---&0\\\bottomrule
\end{tabular}\end{table}

\subsection{What was checked independently}
The degree-10,000 producer uses signed endpoint-orbit updates.
The separate evaluator uses Fibonacci staircase words with Euclidean
matrix reduction. They agree on all $188{,}369{,}412$ retained phase
evaluations. The checker verifies the $182{,}414{,}772$ baseline phase tags
bijectively, so an omitted or repeated phase record cannot pass unnoticed.
Independent sorting of the original unsorted buckets reconstructs all
70,009 cross-Meridian residue groups and the subsequent complete pair sets.
Coverage is checked by exact records, not inferred merely from their counts
or from a matching digest.

The phase result is checked three ways: full generalized-CRT joins,
an independent 16-bit mask computation on $(x\bmod4,y\bmod4)$, and the
weaker four-state parity projection, already sufficient for the final 87.
The degree-2,000 certificate, containing 202,862 Meridians, was completed
first; its common survivor sets agree exactly with the larger inventory
when identified by helm labels.

Five deliberate corruptions---an altered value, an incorrect modulus, a
duplicate tag, an omitted record and an invented pair---were all rejected.
The degree-100 control compares 18,684 residues with literal Fibonacci
words and the polynomial record of \eqref{eq:record}. The optional
image-only extension through periods 42 and 44 also ends with zero pairs;
all 88 period-44 values were separately checked using arbitrary-size Python
integers because $q(44)>2^{63}$.

\paperfigure{degreeprofile}{1}{figures/degree_survivors.pdf}{Exact
unresolved-pair profiles in the degree-10,000 inventory. The phase-compatible
sieve through period 40 has no survivors in the entire displayed range.
Lines join discrete even-degree bounds. The figure is a record of the
finite certificate, with no extrapolation to larger degrees.}{htbp}

\subsection{Reproducibility and scope}
The degree reproducibility package \cite{DegreeVerification} contains the
inventory, compact residue groups, phase witnesses, producer and checker
sources, audit receipts, and a regeneration driver. Large baseline tables
are regenerated; their recorded sizes and hashes identify the original
run. The reindexed edition retains the original computational kernels with
an explicit address-convention adapter. Reversing the written address tail
does not change a helm label, degree, phase, or certified numerical value.

This is a deterministic computer-assisted certificate, not an external
referee report or proof-assistant formalization. Its scope is a bounded
set of Meridians with unbounded phase. The numerical-order verification
in Section~\ref{sec:verification} is a separate computation with its own
coverage proof and execution record.

\section{Fast verification with bounded working storage}
\label{sec:verification}\label{sec:fiftybillion}
\subsection{The completed comparison}
The completed combined run \cite{TrillionVerification} checked
\textbf{1,101,388,071,945 configurations} and certified that each of the
\textbf{first one trillion Markov values in numerical order} is the maximum
of exactly one normalized triple. These counts answer different questions:
the larger is the workload, including possible competitors and conservative
cutoff coverage; the smaller is the guaranteed numerical prefix.
The exact trillionth value and its predecessor are supplied in full in the
selected-values supplement; each has 1,021,609 decimal digits. The title
names the certified numerical prefix, not the larger comparison workload.

Meridian analysis guided the organization by scale. A helm anchors a
family, and its degree determines the limiting logarithmic spacing along
each outward branch. This suggested asking which families can contribute
at a given scale, rather than retaining every value already generated.
Finite-phase corrections still require certified bounds: the degree and
helm alone are not an exact band-entry test.

The production code implements this idea using reduced Farey labels
$p/q$, together with the separate root, and compressed Vieta recurrences.
Groups of neighboring Farey directions share certified matrix bounds.
They let the code select the addresses relevant to a magnitude band
without keeping a separate schedule for every Meridian. The band algorithm
can be formulated entirely in these Farey and matrix terms; the Meridian
work supplied the family-growth viewpoint that guided its development.
The implementation first selects by certified magnitude, then compares
eight-byte residues within each band. Full integers are reconstructed only
for repeated residues. Completed key files are removed before the next
band is processed. Thus the working store depends on the band size rather
than the total number of configurations. Its correctness uses exhaustive
band coverage and exact residue resolution, without the Meridian
collision-exclusion theorems. No controlled comparison isolates a runtime
or storage gain attributable to Meridian coordinates alone.

\begin{table}[htbp]\centering
\caption{Completed comparison and certified numerical coverage.
Overlapping band emissions are not counted as new configurations.}
\label{tab:bandcoverage}
\begin{tabular}{@{}lr@{}}\toprule
Certified numerical-value prefix & 1,000,000,000,000\\
Inner configurations below the cutoff & 1,000,000,419,685\\
Included configurations compared & 1,101,388,071,945\\
Band emissions, including overlap & 1,107,352,458,539\\
Committed bands & 19,287\\
Repeated residue groups / exact members & 12 / 24\\
Equal maxima found & 0\\\bottomrule
\end{tabular}
\end{table}

\subsection{Coverage and why no collision can cross a cleared band}
The finite envelope uses the same height bounds as the earlier
fifty-billion proof \cite{FiftySupplement}. For reduced labels $0<p\le q$,
\[
m_{p/q}\le F_{2(p+q)-1},\qquad
m_{p/q}^{\,2}\ge4\,5^{p+q-2}.
\]
Including the root, the number of configurations of height at most $t\ge2$
is $C(t)=1+\tfrac12\sum_{j=1}^{t}\varphi(j)$, where $\varphi$ is Euler's
totient function. The exact choices are
\[
\begin{gathered}
K=2{,}565{,}100,\qquad B=F_{5{,}130{,}199},\qquad L=3{,}067{,}794,\\
C(K)=1{,}000{,}000{,}419{,}685,\qquad C(L)=1{,}430{,}355{,}600{,}632.
\end{gathered}
\]
Every inner configuration has maximum at most $B$. The exact inequalities
$4\,5^{L-2}\le B^2<4\,5^{L-1}$ ensure that every competitor with maximum
at most $B$ has height at most $L$. This argument counts configurations
before making any claim of unicity.

To schedule the comparisons, 162 cones partition the remaining fraction
labels after the 163 configurations through height 32, including the root.
Here a \emph{cone} means the addresses strictly between two neighboring
Farey labels, after their already retained endpoints are removed.
For endpoints $p_L/q_L<p_R/q_R$, each address in the group has the unique form
\[
(p,q)=u(p_L,q_L)+v(p_R,q_R),\qquad
u,v\ge1,\quad\gcd(u,v)=1.
\]
The endpoints satisfy $p_Rq_L-p_Lq_R=1$. They are obtained by repeatedly
inserting mediants until the next numerator-plus-denominator exceeds 32.
This is a finite partition of address directions, not a partition into
individual Meridians. One Meridian can cross several cones, and one cone
can contain parts of many Meridians.

Figure~\ref{fig:farey-groups} connects the motivating family picture to
this implementation. In the group $0/1<p/q<1/31$, for example,
$(p,q)=(v,u+31v)$. The displayed positive branches of degrees 2 and 4
eventually lie in the rows $v=2$ and $v=4$. Their predictable growth makes
selection by scale natural; the shared cone bounds make that selection
certified for every address in the group, including other families.
Exact positive-matrix
bounds assign each label an interval containing $\log(3m_{p/q})$; the
coefficients are rounded outward at scale $2^{-32}$. The bands cover from
zero through a certified upper endpoint beyond $\log(3B)$, without gaps.
Every configuration whose interval intersects a band is emitted there,
including intervals crossing a boundary. The frozen cone certificate and
integer inequalities are checked before use.

\begin{figure}[p]\centering
\includegraphics[width=\linewidth]{figures/farey_groups_from_meridians.pdf}
\caption{From Meridian growth to certified Farey grouping.
(a) Exact values on two positive branches illustrate the degree-dependent
spacing that motivated magnitude bands; the shaded band is
$128\le\log(3M)<256$. (b) All 162 frozen Farey groups, then a zoom showing
the same families crossing their boundaries. (c) The highlighted group
$0/1<p/q<1/31$ uses $(p,q)=(v,u+31v)$ with positive coprime $u,v$.
Shading selects certified intervals meeting the band in (a); colors pick
out the same branches among all displayed addresses. Groups share matrix
bounds and can contain many Meridian tails. Boundary-crossing intervals
enter both bands. Exact plotted data and the frozen certificate accompany
the source.}
\label{fig:farey-groups}\end{figure}

If two maxima were equal, their actual logarithms would occupy the same
band. Both enclosing intervals would intersect that band, and both exact
residues modulo $2^{64}$ would therefore enter the same comparison.
All keys in a band are partitioned into 32 complete buckets and sorted.
Every member of every repeated-key group is recovered by replaying the
band and is compared exactly. Only then is the band committed and cleared.
Consequently, clearing its keys cannot hide an equality across a boundary.
Neither random-residue assumptions nor family-specific collision exclusions
are used to discharge a repeated group.

All 12 repeated groups contained two configurations. Independent integer
evaluators agreed on their values, and every pair had unequal maxima.
The complete inner population and the outer envelope therefore establish
the first-trillion conclusion in Table~\ref{tab:bandcoverage}.

\subsection{Completion timestamp, elapsed work, CPU time, and storage}
The inherited chain began on \textbf{8 November 2026 at
14:55:01.580398 UTC} (08:55:01.580398 CST). The extension's first retained
band began on \textbf{9 November at 16:53:38.951229 UTC}
(10:53:38.951229 CST). Its last band finished on \textbf{10 November at
03:54:02.997413 UTC}, or \textbf{9 November at 21:54:02.997413 CST}
in St.~Louis. The extension session ran from 16:53:13.152936 UTC on 9 November
(10:53:13.152936 CST) through 03:54:13.271944 UTC on 10 November
(21:54:13.271944 CST on 9 November). The final independent replay ended
at 03:56:16.801036 UTC (21:56:16.801036 CST on 9 November);
verification and replay of a fresh portable extraction ended at
03:59:41.149704 UTC (21:59:41.149704 CST on 9 November).

\begin{table}[htbp]\centering
\caption{Measured resources for the completed retained chain.
The run used eight workers. GiB denotes $2^{30}$ bytes.}
\label{tab:bandresources}
\begin{tabular}{@{}p{.55\linewidth}p{.41\linewidth}@{}}\toprule
Measurement & Recorded amount\\\midrule
Retained active band processing, combined & 86,243.145675 s\newline
\textbf{23 h 57 min 23.146 s}\\
Inherited / extension active processing & 54,470.884742 / 31,772.260933 s\\
Summed native-child CPU, combined & 417,823.596537 s (116.062 h)\\
Inherited / extension native-child CPU & 264,075.377305 / 153,748.219232 s\\
Calendar span, first inherited band to final session end & 133,151.691546 s (36.987 h)\\
Extension calendar span, session endpoints & 39,660.119008 s (11.017 h)\\
Maximum recorded temporary key files & \textbf{1,065,664,392 bytes}\newline
1,016.297 MiB; 0.992 GiB\\
Maximum generator resident memory & 36,468 KiB (35.613 MiB)\\
Verified compressed recovery archive & 38,920,281 bytes (37.117 MiB)\\
Independent final replay & 67.501145 s\\
Portable extraction verification and replay & 71.627535 s\\\bottomrule
\end{tabular}
\end{table}

The under-24-hour figure is retained active elapsed processing, including
the inherited certificate. It excludes pauses, restoration, failed or lost
attempts, and later audits. The combined calendar span exceeds active
processing by 46,908.545871 seconds (13.030 hours); this difference includes
all such gaps and overhead and is not a measure of idle time alone.
The inherited execution record includes 23,436,403,353 configurations
regenerated after an environment loss, with 0.827 hours of lost band work
recorded separately. The inherited execution windows total 17.160 hours, including known lost
work. Three interrupted extension sessions have bounded, rather than exact,
end times. The extension execution windows total 35,390.008304--35,547.876597
seconds; 3,617.747371--3,775.615664 seconds within those windows are outside
retained band time, and 4,112.242411--4,270.110704 seconds fall between
windows. These include overhead and interrupted attempts, not only idle time.
The final evidence preserves the individual session bounds.

The combined retained stages used 49,481.812969 seconds for generation,
25,077.576696 for partitioning, 11,304.684507 for sorting and scans, and
121.285178 for exact-group resolution; controller bookkeeping accounts for
the remaining band time. CPU time sums native-child usage and does not
include an independently totalled parent-process CPU measurement.

The storage peak counts logical temporary key files, including a shard
temporarily duplicated during partitioning. It excludes receipts, source,
backup copies, filesystem overhead, and unrelated work. The generator
memory peak covers that native process only. Continuous whole-workspace
disk and aggregate-memory peaks were not recorded.
\FloatBarrier

\subsection{Replay and retained evidence}\label{sec:verification-evidence}
The final audits checked the frozen sources, all 19,287 linked receipts
(13,638 inherited and 5,649 extension), boundaries, counts, bucket
accounting and retained candidate bytes. A separate checker recomputed the
envelope, independently reconstructed all candidate maxima with polynomial
recurrences, and regenerated every repeated-key band. A fresh extraction
verified all 20,208 manifested archive members and replayed the same final
chain, with no partial or skipped-check flags. This is a receipt-and-candidate
replay, not a second generation of every discarded singleton key.

\Needspace{9\baselineskip}
The frozen recovery archive \cite{TrillionVerification} is
\begin{center}\small\ttfamily
v16\_Trillion\_Verifier\_Recovery.zip
\end{center}
Its SHA-256 and the final extension receipt head are, respectively,
\begin{quote}\footnotesize\ttfamily
6aac7138c8427eb5a3701b27b841e55a75a2e1960c534233261b42375deaeeea\\[5pt]
624c31904f64f8d9434162396a311228f2ece95d495ff2c7dc9d053314ed0c72
\end{quote}
The source includes the final replay reports, resource reconciliation,
statistics and the unchanged historical evidence. Independent here means
a separate implementation within the project, not external peer review.

\subsection{Reusing the completed 500-billion certificate}
The earlier certificate \cite{BandVerification} completed on 9 November
2026 at 15:50:31.046707 UTC (09:50:31.046707 CST), comparing
550,693,634,649 configurations in 13,638 bands. It certified the first
500 billion values, with four repeated groups, 15 h 07 min 50.885 s of
retained active work and a 754,846,136-byte temporary key-file peak.
Its unchanged final receipt head is
\begin{quote}\footnotesize\ttfamily
4642f18be7adf418d5399ffa87825dc2183dae6808ef7516e0dd0b1d704b9b6d.
\end{quote}
The separate extension adds 550,694,437,296 configurations and
8 h 49 min 32.261 s of retained active work. The enlarged envelope admits
no new configuration into an already cleared band: the certified lower
endpoint of every newly admitted interval lies beyond the old cutoff.
Intervals crossing the join are emitted again. Each address is counted
only once, in the band containing its lower interval endpoint. All
550,693,634,649 inherited configurations lie within the new inner height.
The exact join proof and both frozen manifests accompany the evidence.
Here $C(K-1)=999{,}999{,}913{,}445$ and
$C(K)=1{,}000{,}000{,}419{,}685$; thus the inner population suffices for
the claimed first-trillion prefix.

\Needspace{19\baselineskip}
\subsection{Comparison with Tan--Zhang}
Tan and Zhang~\cite{TanZhang2026} report uniqueness for
239,536,376,556 normalized maxima through $10^{500000}$, in the computation
archived on 26 October 2026. Their 48-bit screening and replay modulo
$2^{128}$ provide a useful recent comparison. The 13-group, 91-job screen
processes 3,113,973,008,796 records, including repeated coverage.
Our completed trillion-value prefix compares 1,101,388,071,945
configurations in 1,107,352,458,539 band emissions, using 64-bit residues
within certified magnitude bands and full-integer resolution of repeats.
These larger workload counts are distinct from the numerical-prefix sizes.
Both methods use certified size information. Tan--Zhang use it to enforce
their common cutoff, then compare balanced subtree groups in all pair jobs.
Here the bounds schedule local magnitude bands whose completed keys can
be cleared. Figure~\ref{fig:verification-partitions} shows this difference
and the Meridian reasoning behind our choice of organization.

Storage and timing must be compared by scope. Tan and Zhang report about
184.27 GB of five-byte payload for the largest pair job and recommend
250 GB of available disk; their original target replay used 16 workers.
Our completed run used eight workers and a maximum recorded 1,065,664,392
bytes (1.066 GB; 0.992 GiB) of temporary key files, with 23 h 57 min 23.146 s of
retained active processing. Neither payload figure is a measured
whole-machine storage peak. Tan and Zhang explain that their interrupted,
multi-day run's partial timers do not establish a reliable total runtime,
so a wall-clock or CPU speedup ratio is not justified. The comparison
uses their cited version 1, still current when checked on 9 November 2026.

\begin{figure}[p]\centering
\includegraphics[width=\linewidth]{figures/verification_partition_comparison.pdf}
\caption{Two organizations of the comparison workload. Diagram geometry
is schematic; partition counts and screen totals come from the completed
runs. Meridian growth guided our band schedule, implemented with Farey-cone
bounds. Tan--Zhang~\cite{TanZhang2026} balance their frontier subtrees into 13 groups and screen
all 91 unordered group pairs, including diagonals. Their nonprefix
configurations enter 13 jobs; our certified boundary overlaps cause some
repeat emissions. Ratios count original screening records, excluding
candidate replay and audits; they are not CPU speedups. Storage labels
state the measured or reported components. Both methods require certified
size bounds and modular arithmetic. The comparison does not assert a
whole-machine storage bound or a total-runtime ratio.}
\label{fig:verification-partitions}\end{figure}

\subsection{Selected decimal values and run statistics}
The selected-values supplement supplies the \emph{complete base-10
expansions} of six selected values: the trillionth Markov value and
its predecessor (counting $1$ first), the last value below and first value
above $10^{1000000}$, and the last value below and first value above
$10^{999999}$. The last of these is the first Markov value with one million
decimal digits. Each integer occupies one plain-text file, compressed
losslessly in the supplementary ZIP, with its address and checksum.
The six files contain 6,043,218 digits in total.
The expansions were first posted on Zenodo on 9 November 2026
\cite{SelectedValues}. The completed unicity certificate and subsequent
rank checks confirmed the two distinct-value ranks on 10 November 2026
at 04:18:33.296330 UTC (9 November, 22:18:33.296330 CST); the decimal
digits are unchanged. The earlier public record exposes its posting date
without a time of day. Table~\ref{tab:trillion-statistics} records the completed
run and the exact selected-value calculations.

\begin{table}[htbp]\centering
\caption{Additional statistics for the completed trillion-value verification.
Logarithmic gaps use base 10 unless otherwise stated.}
\label{tab:trillion-statistics}
\begin{tabular}{@{}p{.53\linewidth}p{.43\linewidth}@{}}\toprule
Statistic & Value or scope\\\midrule
Digits in the selected 999,999,999,999th value & 1,021,609\\
Digits in the selected trillionth value & 1,021,609\\
Logarithmic gap between those two values &
$\log_{10}(\text{larger}/\text{smaller})$\newline
$\approx3.89601074127\times10^{-7}$\\
Smallest logarithmic gap in the entire prefix & Not recorded by this verifier\\
Full $2^{64}$ residue-match groups within bands & 12 groups; 24 member occurrences\\
Bands containing a repeated residue & 11 of 19,287 (0.05703\%)\\
Nominal band width in $\log(3M)$ & 128 natural-log units\\
Same width in $\log_{10}M$ & $128/\log 10\approx55.5897$\\
Bands covering the combined target envelope & 19,287 committed\\
Distinct Markov values with exactly one million digits & 1,916,520\\
Full decimal digits supplied in the six files & 6,043,218\\\bottomrule
\end{tabular}
\end{table}

The band total comprises 13,638 inherited bands and 5,649 extension
bands. Of these, 19,285 have width 128 in $\log(3M)$; the two end bands
have widths 106.866844075 and 125.850758210. Boundary overlaps account
for 5,964,386,594 additional emissions (about 0.542\% of included
configurations). The mean is 57,414,448 emissions per band and the maximum
is 114,821,055. Residue groups and their members are occurrences within
committed bands, not a globally deduplicated pair count.

The global closest-pair gap cannot be inferred from these matches:
singleton keys are discarded, and the verifier keeps no global
nearest-neighbor statistic. The displayed gap belongs only to the specified
consecutive pair. The million-digit value count is the exact difference
$958{,}144{,}590{,}422-958{,}142{,}673{,}902$; the first million-digit
value has rank 958,142,673,903, counting 1 first.
\FloatBarrier

\subsection{Earlier computations and their dates}
The earlier fifty-billion verification \cite{Verification,FiftySupplement}
completed on \textbf{28 October 2026}. Its recorded execution ran from
03:32:57 to 05:38:34 CDT (08:32:57.096455--10:38:33.644612 UTC), including
the final audit. Two coordinator invocations occupied 7,492.102807 seconds;
with the original ten-billion anchor, the cumulative recorded execution
was \textbf{2 h 18 min 50.980 s}. It compared 54,940,210,994 new retained
configurations, resolved all 346 repeated primary-residue pairs, and found
no equal maxima. Its cutoff was $F_{1{,}147{,}147}$. The dated version-4
supplement preserves its coverage proof, hardware, stage timings, and
audit scope. Those historical timings are not part of the new run.

The earlier Claude-assisted search in the working draft
\cite{HistoricalClaude}, pp.~38--40, reports 9,581,528,580 sorted triples
against $10^{100{,}000}$ in \textbf{24 minutes} on a two-core machine with
7 GB of memory. All 21 repeated-residue pairs separated under a second
modulus. Its public announcement \cite{HistoricalAnnouncement} is dated
\textbf{23 October 2026, 09:54:57.771 CDT} (14:54:57.771 UTC) and uses
the wording ``9.3 billion.'' This dates the announcement, not execution.
The original execution timestamps and floating-point cutoff certificate
were not recovered; this remains a historical report, separate from the
later certified numerical prefixes.

\section{What remains to prove}
The organization now separates three questions. The address bijection
settles coverage of configurations. Fixed-degree ordering and the two
collision windows restrict equality of maxima. Complete residue witnesses
settle the remaining comparisons for the degree-bounded family in
Theorem~\ref{thm:degreebound}. The new computation compares more than 1.1 trillion configurations and
excludes every competitor for the first one trillion values in numerical
order. Meridian analysis helped turn the growth of related addresses
into a plan for comparing values by scale. The production implementation
uses certified Farey-cone bounds, compact residues, and cleared magnitude
bands, with 23.956 hours of retained active processing and a 0.992-GiB
recorded temporary key-file peak. These measurements describe the combined
algorithm and implementation; they do not measure the contribution of
Meridian coordinates in isolation. The numerical-prefix certificate can
be stated and checked without the Meridian collision theorems.

For unrestricted unicity the unresolved pair has different Meridian
degrees, the same modulo-27 class, and different Farey numerators.
It must satisfy both its phase rectangle and its numerator--denominator
window. A proof must exclude those candidates uniformly as the degrees
and numerators grow. Enlarging a finite certificate alone does not supply
that step. Likewise, an invertible corridor recurrence or a long modular
period does not by itself prevent an earlier match of one scalar residue.

Corridors offer a way to formulate the next comparison with explicit
entrance states and independently chosen wall lengths. Their positive
corrections are exact and telescope; the common-prefix snake calculation
offers a different reduction to a quadratic in primitive counts.
Neither mechanism has yet been shown to cover every unrestricted pair.
The purpose of retaining their precise hypotheses is to make the remaining
uniform statement identifiable, rather than hide it inside an induction.

\subsection*{Data and code}
The editable source accompanying this edition includes all figure assets,
the catenary, landscape, and Farey-grouping figure generators, a source and figure inventory, and checks
used for this rewrite. The separate degree reproducibility package contains
the full computational evidence cited in Section~\ref{sec:certificate}.
The new run's final evidence, resource reconciliation, and read-only
release checks are included with the source. Its frozen recovery archive
contains the complete retained receipt chain, candidate identities,
executables, source hashes, and independent checker \cite{TrillionVerification,BandVerification}.
The earlier fifty-billion proof and timing supplement remains a dated
historical companion; its full frozen archive is cited separately
\cite{Verification,FiftySupplement}.
The corridor derivations are developed further in the supplementary
research record \cite{CorridorRecord}. Numerical drawings are explanatory;
the arithmetic claims use the displayed identities or complete certificates.

\subsection*{Funding and competing interests}
No funding was received. The author declares no competing interests.

\section*{Author contributions and AI disclosure}
\noindent\textbf{Author contributions.}
Elleard Felix Webster Heffern conceived and directed the project. His
contributions were: the precise catenary construction and descent algorithm;
viewing two-dimensional descent outputs over a two-dimensional input
landscape; the project's first identification of Meridians, phasors and
corridors; formulation of the indexing system; the precise Fibonacci-matrix
and six-piece snake-graph analytical approaches; proposals to compare
features along Meridians using different moduli; the proposed proportionality
between logarithmic growth and degree; the observation suggesting a finite
collision zone; and the proposal to organize computational verification
by scale, using Meridian helms to understand starting locations and
degrees to understand logarithmic spacing. This last insight guided the
band organization; the production implementation uses certified bounds
on groups of Farey addresses.

\medskip
\noindent\textbf{AI assistance.}
ChatGPT (OpenAI) supplied the remaining substantial mathematical,
computational and editorial development within this author-directed
framework: detailed derivations and proof construction, examples and
counterexamples, algorithm and verifier implementation, checking routines,
computational analysis, figures, literature assistance, and manuscript
organization, drafting and revision. Earlier geometric-descent work also
used Claude (Anthropic). This assistance included substantive mathematics
and code. These contribution statements concern the development of this
project; established results and earlier constructions retain their cited
attributions. The author retains responsibility for checking the arguments,
computations and references and for approving the final manuscript.

\makeatletter
\enddoc@text
\global\let\enddoc@text\relax
\makeatother
\clearpage
\thispagestyle{plain}
\noindent\begin{minipage}{\linewidth}
\centering
\includegraphics[width=\linewidth,height=.65\textheight,keepaspectratio]{figures/zeckendorf_digit_patterns.pdf}
\captionof*{figure}{\textit{sneak peak:} Fibonacci digits reveal another kind
of order. Each row writes a Markov value as a sum of nonconsecutive
Fibonacci numbers ($F_2=1$, $F_3=2$); dark tiles mark the summands.
The top panels follow two Meridians. The lower panels follow the two walls
of the $5\to13$ phasor-capped corridor ($1/2\to1/3$ in fraction labels).
From the leading digit onward, the strings increasingly resemble the
displayed templates; orange marks show the first difference.
These finite examples offer a glimpse of ongoing work, not a general
collision-exclusion result. Exact digit strings and plotting source are included.}
\end{minipage}\par

\end{document}